\documentclass[12pt,a4paper,reqno,twoside]{amsart}

\usepackage[english]{babel}
\usepackage{iftex}
\ifPDFTeX\else
  \usepackage[no-math]{fontspec}
  \DeclareMathAlphabet{\mathbf}{TU}{lmr}{b}{n}
\fi

\ifdefined\XeTeXversion
  ="Latin Modern Math" at 12pt
  \font\dsoneS="Latin Modern Math" at 8pt
  \font\dsoneSS="Latin Modern Math" at 6pt
  \newcommand{\mathds}[1]{\mathord{\mathchoice
  {\hbox{\dsone\char"1D7D9}}{\hbox{\dsone\char"1D7D9}}
  {\hbox{\dsoneS\char"1D7D9}}{\hbox{\dsoneSS\char"1D7D9}}}}
\else
  \usepackage{dsfont}
\fi
\usepackage[symbol*,ragged]{footmisc}
\usepackage[colorlinks,linkcolor=red,anchorcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{color,xcolor}
\usepackage{booktabs}

\usepackage{geometry}
\usepackage{amssymb}
\usepackage{amsmath}
\usepackage{mathrsfs}
\usepackage{amsfonts}

\usepackage{amsthm}
\usepackage{amsxtra}
\usepackage{graphicx}
\IfFileExists{latexsym.sty}{\usepackage{latexsym}}{}

\allowdisplaybreaks[4]

\theoremstyle{plain}
\newtheorem{theorem}{\normalfont\scshape Theorem}[section]
\newtheorem{proposition}{\normalfont\scshape Proposition}[section]
\newtheorem{lemma}[proposition]{\normalfont\scshape Lemma}

\newtheorem{corollary}[theorem]{\normalfont\scshape Corollary}
\theoremstyle{remark}
\newtheorem*{remark*}{\normalfont\scshape Remark}

\numberwithin{equation}{section}
\addtocounter{footnote}{1}

\renewcommand{\footnoterule}{
	\kern -3pt
	\hrule width 2.5in height 0.4pt
	\kern 3pt
}



\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\PP}{\mathcal P}
\newcommand{\NN}{\mathcal N}
\hypersetup{pdftitle={On the Waring--Goldbach problem for k-th powers with Piatetski--Shapiro primes},
pdfauthor={Linji Long, Jinjiang Li, Yuhua Zhao, Min Zhang}}
\DeclareMathSizes{10}{10}{8}{6}
\begin{document}
\title[On the Waring--Goldbach problem with Piatetski--Shapiro primes]
{On the Waring--Goldbach problem for $k$-th powers\\ with Piatetski--Shapiro primes}
\author[Linji Long, Jinjiang Li, Yuhua Zhao, Min Zhang]
       {Linji Long \quad \& \quad Jinjiang Li \quad \& \quad Yuhua Zhao \quad \& \quad Min Zhang}

\address{[Linji Long] Department of Mathematics, China University of Mining and Technology,
         Beijing 100083, People's Republic of China}
\email{linji.long.math@gmail.com}

\address{[Jinjiang Li] (Corresponding author) Department of Mathematics, China University of Mining and Technology,
         Beijing 100083, People's Republic of China}
\email{jinjiang.li.math@gmail.com}

\address{[Yuhua Zhao] Department of Mathematics, China University of Mining and Technology,
         Beijing 100083, People's Republic of China}
\email{yuhua.zhao.math@gmail.com}

\address{[Min Zhang] College of Mathematical Science, Beijing Information Science and Technology University,
         Beijing 100192, People's Republic of China}
\email{min.zhang.math@gmail.com}
\date{}

\footnotetext[1]{Jinjiang Li is the corresponding author.
}

\begin{abstract}
Let $k\geqslant3$, $s=2k+1$ and $2426/2817<\gamma_i\leqslant1$
for $1\leqslant i\leqslant s$. Assuming weak Bombieri--Lang over
$\mathbb Q$, we obtain an asymptotic formula for the number of
ordered representations of a large admissible integer as
$p_1^k+\cdots+p_s^k$, where the primes $p_i$ are distinct and
$p_i=[n_i^{1/\gamma_i}]$, provided that
$\sum_{i=1}^s(1-\gamma_i)<\tau_k$. We have $\tau_3=1/4$,
$\tau_4=1/8$, $\tau_5=1/12$ and $\tau_k\sim2/k^2$.
In particular, all $s$ primes may belong to the same sequence
$[n^{1/\gamma}]$ for $1-\tau_k/s<\gamma<1$. A mixed mean value
gives a wider range when at most $\lfloor k/2\rfloor$ primes are
restricted. We also obtain a weighted asymptotic formula.
\end{abstract}
\maketitle

\section{Introduction}

Let $0<\gamma\leqslant1$. We write
\begin{equation*}
\NN_\gamma=\{[n^{1/\gamma}]:n\in\N\},\qquad
\PP_\gamma=\{p:p\ \text{is prime},\ p\in\NN_\gamma\},
\end{equation*}
where $[x]$ denotes the greatest integer not exceeding $x$.
For $\gamma<1$ we call the elements of $\PP_\gamma$
Piatetski--Shapiro primes of type $\gamma$ \cite{PS}.
Thus $\PP_1$ consists of all primes.

For $k\geqslant3$, Akbal and G\"ulo\u{g}lu \cite[Theorem~1.1]{AG}
obtained an asymptotic formula for sums of $s$ $k$th powers of primes
in $\PP_\gamma$ when $s>2t$ and $\gamma$ is sufficiently close to $1$.
Their choice of $t$ requires, for some $\eta\geqslant0$,
\begin{equation*}
 \int_0^1\bigg|\sum_{n\leqslant X}e(\alpha n^k)\bigg|^{2t}\dd\alpha
 \ll X^{2t-k}(\log X)^\eta .
\end{equation*}
For nine cubes, taking $t=4$ gives $\gamma>1331/1334$.
In a separate paper \cite[Theorem~1.1]{AGH} they obtained the upper
bound $(4k-2)\log k-(2\log 2-1)k-1$ for the number of summands
required for solubility when $k$ is sufficiently large and
$\gamma$ is sufficiently close to $1$ in terms of $k$.

For nine cubes, Long, Li, Zhang and Sui
\cite[Theorem~1.1 and Corollary~1.2]{LLZS} allowed the types to vary
with the summands. Their asymptotic formula gives $p_i$ the weight
$p_i^{1-\gamma_i}(\log p_i)/\gamma_i$. For a common type they proved
that every sufficiently large odd integer is a sum of nine cubes of
primes in $\PP_\gamma$ for $317/320<\gamma<1$.

For ordinary primes, Guo \cite[Theorem~4]{Guo}, assuming weak
Bombieri--Lang over $\mathbb Q$, obtained an asymptotic formula for
ordered representations by $s\geqslant2k+1$ distinct prime $k$th
powers. His proof combines a large value estimate for prime Weyl sums
with the critical mean value of Davidson and Wooley
\cite{DWblock,DWdiag}.

We study the equation
\begin{equation*}
 p_1^k+\cdots+p_{2k+1}^k=N,\qquad
 p_i\in\PP_{\gamma_i},\quad p_i\ne p_j\quad(i\ne j).
\end{equation*}
We retain Guo's $2k+1$ summands and count representations both
with weight one and with the normalized weights
$p_i^{1-\gamma_i}/\gamma_i$. For seven cubes the local conditions
are $2\nmid N$ and $9\nmid N$ \cite[\S2]{Guo}. Under the hypothesis
below, all seven primes may lie in $\PP_\gamma$ for $27/28<\gamma<1$.

We assume weak Bombieri--Lang over $\mathbb Q$, which Davidson and Wooley
\cite[Theorem~1.1]{DWweyl} deduce from strong Bombieri--Lang.
For every smooth projective
geometrically integral variety $V/\mathbb Q$ of positive dimension
with big canonical bundle, $V(\mathbb Q)$ is not Zariski dense in $V$.

Throughout the paper let $k\geqslant3$, $s=2k+1$ and $P=N^{1/k}$.
We call $N$ admissible if for every $q\geqslant1$ the congruence
\begin{equation*}
x_1^k+\cdots+x_s^k\equiv N\pmod q,\qquad (x_1\cdots x_s,q)=1
\end{equation*}
is soluble. Write $e(t)=\exp(2\pi it)$ and put
\begin{equation*}
C_k(q,a)=\frac1{\varphi(q)}\sideset{}{^*}\sum_{x\bmod q}e(ax^k/q),
\qquad
\mathfrak S_{k,s}(N)=\sum_{q=1}^\infty\,\sideset{}{^*}\sum_{a\bmod q}
 C_k(q,a)^s e(-aN/q),
\end{equation*}
where the asterisks indicate summation over reduced residue classes.
For admissible $N$ we have $\mathfrak S_{k,s}(N)\asymp1$ by
\cite[\S2]{Guo}.

For $3\leqslant k\leqslant10$ define $\tau_k$ by
\begin{equation}\label{eq:dk}
\begin{array}{c|rrrrrrrr}
k&3&4&5&6&7&8&9&10\\ \hline
1/\tau_k&4&8&12&16&24&32&44&56
\end{array}.
\end{equation}
For $k\geqslant11$ put $\tau_k=(1+t_k)/k^2$. To define $t_k$, write
\begin{equation*}
 r=k-j+1,\quad \sigma_j=1-j+(j+1)t,\quad
 \omega_j=1-k+(2j+1)t\qquad(3\leqslant j\leqslant k-2).
\end{equation*}
Let $t_k$ be the largest $t\in[0,1]$ for which
\begin{equation}\label{eq:tk}
 \frac{1+t}k+\max\bigg\{\sigma_j,\
 \frac{\omega_j}j+\frac{(j-1)\sigma_j}{jr},\
 \sigma_j+\frac{\omega_j-\sigma_j}j-\frac{2t-\sigma_j}{jr}
 \bigg\}\leqslant t
\end{equation}
for every integer $j$ in this range with $\omega_j>0$.
Section \ref{sec:multi} gives $t_k$ and shows that $\tau_k\sim 2/k^2$.

Let $\gamma_0=2426/2817$ and $1\geqslant\gamma_1\geqslant\cdots\geqslant\gamma_s>\gamma_0$.
Put $d_i=1-\gamma_i$ and $B_0=\sum_{i=1}^s b_i$, where each $b_i$ is
either $\gamma_i$ or $1$. These choices give weights $1$ and
$p_i^{1-\gamma_i}/\gamma_i$, respectively. We count ordered representations.

\begin{theorem}\label{thm:main}
Assume weak Bombieri--Lang over $\mathbb Q$. Let $\gamma_i,b_i$ be as above.
Suppose that
\begin{equation}\label{eq:ordinary-condition}
\sum_{i=1}^s d_i<\tau_k .
\end{equation}
Then, as $N$ tends to infinity through admissible integers,
\begin{align}
&\sum_{\substack{p_1^k+\cdots+p_s^k=N\\
p_i\in\PP_{\gamma_i},\ p_i\ne p_j\ (i\ne j)}}
 \prod_{i=1}^s\frac{b_i}{\gamma_i}p_i^{b_i-\gamma_i}\notag\\
&\qquad=\mathfrak S_{k,s}(N)
 \frac{\prod_{i=1}^s b_i\Gamma(b_i/k)}{\Gamma(B_0/k)}
 \frac{N^{B_0/k-1}}{(\log N)^s}
 +O\bigg(\frac{N^{B_0/k-1}}{(\log N)^{s+1}}\bigg).
\label{eq:main}
\end{align}
Alternatively, let $1\leqslant h<s$ be an integer, put $n=s-h$
and choose integers $2\leqslant r_j\leqslant\lfloor(k+2)/2\rfloor$
for $n<j\leqslant s$. Let
\begin{equation}\label{eq:ri}
 R=\sum_{j=n+1}^s\frac1{r_j}<1.
\end{equation}
For $i\leqslant n<j$ put
\begin{equation}\label{eq:cost}
 \Delta_{ij}=\max\{(r_j-1)d_i,\ r_jd_j-1,\
 kd_j-(k+3-2r_j)-(r_j-2)d_i\}.
\end{equation}
Then \eqref{eq:main} holds provided that there exist nonnegative
$a_{ij}$ satisfying
\begin{align}
\sum_{i=1}^n a_{ij}&=1\quad(j>n),\qquad
 \sum_{j=n+1}^s\frac{k+1-r_j}{r_j}a_{ij}\leqslant1\quad(i\leqslant n),
 \label{eq:capacity}\\*
\sum_{i=1}^n d_i&+\sum_{i\leqslant n<j}\frac{a_{ij}\Delta_{ij}}{r_j}
 <(1-R)\tau_k .\label{eq:extra-condition}
\end{align}
\end{theorem}

Taking $b_i=\gamma_i=\gamma$ for all $i$, we have $B_0=s\gamma$
and \eqref{eq:ordinary-condition} reduces to $s(1-\gamma)<\tau_k$.

\begin{corollary}\label{cor:all}
Assume weak Bombieri--Lang over $\mathbb Q$. Let
$1-\tau_k/(2k+1)<\gamma<1$. The number of ordered representations
of an admissible integer $N$ as the sum of $s=2k+1$ $k$th powers
of distinct primes in $\PP_\gamma$ is
\begin{equation}\label{eq:all}
\mathfrak S_{k,s}(N)
\frac{\{\gamma\Gamma(\gamma/k)\}^s}{\Gamma(s\gamma/k)}
\frac{N^{s\gamma/k-1}}{(\log N)^s}
+O\bigg(\frac{N^{s\gamma/k-1}}{(\log N)^{s+1}}\bigg).
\end{equation}
In particular, every sufficiently large admissible $N$ has such a
representation.
\end{corollary}

More generally, suppose that $m$ of the primes are required to lie
in $\PP_\gamma$, with $0<\gamma<1$, and that the other $s-m$ primes
are unrestricted. Theorem \ref{thm:main} gives \eqref{eq:main}
provided that
\begin{equation}\label{eq:mrange}
\gamma>
\begin{cases}
\displaystyle\max\bigg\{\gamma_0,1-\frac{1+\tau_k/m}{m+1},
            1-\frac{k+1-2m+\tau_k/m}{k}\bigg\},
 &1\leqslant m\leqslant\lfloor k/2\rfloor,\\[5pt]
\displaystyle 1-\frac{\tau_k}{m},
 &\lfloor k/2\rfloor<m\leqslant 2k+1 .
\end{cases}
\end{equation}
For $m\leqslant\lfloor k/2\rfloor$ take $h=m$, $r_j=m+1$ and
$a_{ij}=1/n$. Then
\begin{equation*}
 R=\frac m{m+1},\qquad
 \sum_{j=n+1}^s\frac{k+1-r_j}{r_j}a_{ij}
 =\frac{m(k-m)}{n(m+1)}<1,
\end{equation*}
and \eqref{eq:extra-condition} reduces to
\begin{equation*}
 m\max\{0,(m+1)(1-\gamma)-1,k(1-\gamma)-(k+1-2m)\}<\tau_k.
\end{equation*}
For $m>\lfloor k/2\rfloor$ use \eqref{eq:ordinary-condition}.

For $k=3$ and $m=1,\ldots,7$ the respective lower bounds in
\eqref{eq:mrange} are
\begin{equation*}
\frac{2426}{2817},\quad\frac78,\quad\frac{11}{12},\quad
\frac{15}{16},\quad\frac{19}{20},\quad\frac{23}{24},\quad\frac{27}{28}.
\end{equation*}
For $k=4$ we may restrict two primes to the same set $\PP_\gamma$
for any $\gamma_0<\gamma<1$.

For unequal types, suppose that $\gamma_1=\cdots=
\gamma_{\lfloor k/2\rfloor}=1$. Then \eqref{eq:main} holds provided that
\begin{equation*}
 \sum_{i<s}d_i<\tau_k/2,\qquad \gamma_s>\gamma_0 .
\end{equation*}
Indeed, take $h=1$, $r_s=2$ and $a_{is}=1/\lfloor k/2\rfloor$
for $i\leqslant\lfloor k/2\rfloor$, with the remaining $a_{is}=0$.
Then $R=1/2$, $(k-1)a_{is}/2\leqslant1$ and $a_{is}\Delta_{is}=0$.

The table gives the lower bounds for $\gamma$ in Corollary \ref{cor:all}.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\small\setlength{\tabcolsep}{2.5pt}\begin{tabular}{ccccccc}
\toprule
$k$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$\\
Bound & $27/28$ & $71/72$ & $131/132$ & $207/208$ & $359/360$ & $543/544$\\
\midrule
$k$ & $9$ & $10$ & $11$ & $12$ & $13$ & $14$\\
Bound & $835/836$ & $1175/1176$ & $804271/804793$ &
 $666263/666600$ & $233867/233961$ & $1567869/1568378$\\
\bottomrule
\end{tabular}
\end{center}

\noindent{\it The range in \eqref{eq:mrange}.}
Neither condition in Theorem \ref{thm:main} gives a wider range
for a common type. Put $d=1-\gamma$. By \eqref{eq:ri},
$h<\lfloor(k+2)/2\rfloor$.
If $m>\lfloor k/2\rfloor$, then \eqref{eq:ordinary-condition} gives
$md<\tau_k$ directly. Under the alternative hypothesis we have
$h<m$ and $r_j\leqslant m$ for $j>n$, so
\begin{equation*}
 (m-h)d\leqslant\sum_{i\leqslant n}d_i<(1-R)\tau_k
 \leqslant(1-h/m)\tau_k .
\end{equation*}
Let $m\leqslant\lfloor k/2\rfloor$. Under \eqref{eq:ordinary-condition},
or under \eqref{eq:extra-condition} with $h<m$, we have
$d<\tau_k\leqslant1/k$, which implies the first line of
\eqref{eq:mrange}. For $h\geqslant m$ we have $d_1=\cdots=d_n=0$,
so \eqref{eq:capacity} and \eqref{eq:extra-condition} give
\begin{align*}
 \sum_{j=s-m+1}^s
 \frac{\tau_k+\max\{0,r_jd-1,kd-(k+3-2r_j)\}}{r_j}
 \leqslant & \,\, R\tau_k+
 \sum_{i\leqslant n<j}\frac{a_{ij}\Delta_{ij}}{r_j}\\
 < & \,\, \tau_k .
\end{align*}
Averaging over these indices gives, for some $r=r_j$,
\begin{equation*}
 \frac{\tau_k+\max\{0,rd-1,kd-(k+3-2r)\}}{r}<\frac{\tau_k}{m}.
\end{equation*}
It follows that $r>m$ and
\begin{equation*}
 d<\min\bigg\{\frac{1+\tau_k(r/m-1)}{r},
              \frac{k+3-2r+\tau_k(r/m-1)}{k}\bigg\}.
\end{equation*}
Both bounds decrease with $r$. Taking $r=m+1$ therefore gives
the first line of \eqref{eq:mrange}.

\noindent{\it Notation and outline of the proof.}
Write $\T=\R/\Z$ with normalized Lebesgue measure and let $\|x\|$
denote the distance of $x$ to the nearest integer. We write $n\sim X$
for $X<n\leqslant2X$. The letter $\eps$ denotes an arbitrarily small
positive constant which may vary from line to line. Implied constants
may depend on $k$, the fixed types and $\eps$. Put
\begin{align*}
R_X(\alpha) = & \,\, \min_{q\in\N}(q+X^k\|q\alpha\|),\qquad
 f_X(\alpha)=X^{-1}\sum_{n\sim X}e(\alpha n^k),\\
F_{\gamma,b}(\alpha;X) = & \,\, \frac b\gamma
 \sum_{\substack{p\leqslant X\\p\in\PP_\gamma}}
 p^{b-\gamma}e(\alpha p^k),\\
\mathfrak M = & \,\, \{\alpha\in\T:R_P(\alpha)\leqslant P^c\},\qquad
\mathfrak m=\T\setminus\mathfrak M,
\end{align*}
where $c>0$ is sufficiently small. We use the critical mean value
\begin{equation}\label{eq:dw}
\int_\T\bigg|\sum_{1\leqslant x\leqslant X}a_xe(\alpha x^k)\bigg|^{2k}
 \dd\alpha\ll X^\eps\bigg(\sum_{1\leqslant x\leqslant X}|a_x|^2\bigg)^k
\end{equation}
of Davidson and Wooley \cite[Theorem~1.5]{DWdiag}, with a single
degree $k$ and their auxiliary parameter sufficiently large.
For $\gamma=1-d$ this gives
\begin{equation*}
 \int_\T |X^{-1}F_{\gamma,1}(\alpha;X)|^{2k}\dd\alpha
 \ll X^{-2k+\eps}(X^\gamma X^{2d})^k=X^{-k+kd+\eps}
\end{equation*}
since $\#(\PP_\gamma\cap[1,X])\ll X^\gamma$.
To compensate for the factor $X^{kd}$, we estimate the large values
of the individual sums by Guo's coprime kernel in Section \ref{sec:kernel}.
For $6\leqslant k\leqslant10$ we use Proposition \ref{prop:centre}.
For $k\geqslant11$ we estimate the contribution of the exceptional
frequencies by Proposition \ref{prop:multi}. The mixed moment in
Proposition \ref{prop:mix} allows us to treat the last $h$ sums
under \eqref{eq:extra-condition}.

On the minor arcs only the first sum requires a uniform comparison
with ordinary primes, since $d_1<\tau_k/s$ by \eqref{eq:D}.
On the major arcs we use Proposition \ref{prop:ap} for each summand.

\section{A uniform comparison over primes}\label{sec:comparison}

\begin{proposition}\label{prop:global}
Suppose that $k\geqslant3$ and $0\leqslant d=1-\gamma<\tau_k/(2k+1)$.
There exists $\delta>0$ such that, uniformly for $\alpha\in\R$,
\begin{equation}\label{eq:u-global}
F_{\gamma,1}(\alpha;X)-F_{1,1}(\alpha;X)\ll X^{1-\delta}.
\end{equation}
The same estimate holds on inserting $\log p$ in both sums.
\end{proposition}

We include a Dirichlet character in the following lemma for use in
Section \ref{sec:ap}.
Write $\mathds{1}_E$ for the indicator of $E$.

\begin{lemma}\label{lem:vaaler}
Let $0<d=1-\gamma<1/5$, $0<\eta<1/100$ and
$H_0=\lfloor X^{d+\eta}\rfloor$. Let $\chi$ be any Dirichlet character,
including the character modulo one, and $I\subset(X,2X]$ an interval. Put
\begin{equation*}
\mathcal H_\pm(H)=\{h\in\Z:H\leqslant\pm h<2H,\ |h|\leqslant H_0\},
\end{equation*}
where $H$ runs over the powers of two between $1$ and $H_0$. Then
\begin{align}
&\sum_{p\in I}\bigg(\frac{p^d}{\gamma}\mathds{1}_{\PP_\gamma}(p)-1\bigg)
  (\log p)\chi(p)e(\alpha p^k)\notag\\
&\qquad\ll X^{1-\eta+\eps}+
\sum_\pm\sum_H\max_{J\subset I}
\sum_{h\in\mathcal H_\pm(H)}
\bigg|\sum_{n\in J}\Lambda(n)\chi(n)e(\alpha n^k+hn^\gamma)\bigg|,
\label{eq:u-vaaler}
\end{align}
where the maximum is over subintervals $J$.
\end{lemma}

\begin{proof}
Replacing the sum over primes by the corresponding sum with $\Lambda(n)$
and $\mathds{1}_{\NN_\gamma}(n)$ costs $O(X^{1/2+d+\eps})$.
With $\psi(x)=x-\lfloor x\rfloor-1/2$ we have
\begin{align*}
\mathds{1}_{\NN_\gamma}(n)
 = & \,\, \lfloor-n^\gamma\rfloor-\lfloor-(n+1)^\gamma\rfloor\\
 = & \,\, (n+1)^\gamma-n^\gamma+
\psi(-(n+1)^\gamma)-\psi(-n^\gamma).
\end{align*}
The first difference, multiplied by $n^d/\gamma$, is $1+O(X^{-1})$.
By Vaaler's approximation \cite{Vaaler},
\begin{equation*}
\psi(x)=\sum_{1\leqslant |h|\leqslant H_0}c_he(hx)
+O\bigg(\frac{\mathcal F_{H_0+1}(x)}{H_0+1}\bigg),
\qquad
c_h\ll |h|^{-1},\quad
\mathcal F_H(x)=\frac1H\bigg|\sum_{j=1}^He(jx)\bigg|^2 .
\end{equation*}
The error bound holds also at integers, since $\mathcal F_H(0)=H$.
By positivity, the Fourier expansion of $\mathcal F_{H_0+1}$ and the
second derivative estimate \cite[Chapter 2]{GK}, the error terms contribute
\begin{align*}
 \ll & \,\, \frac{X^{d+\eps}}{H_0}
 \sum_{j=0}^1\sum_{X<n\leqslant2X}\mathcal F_{H_0+1}((n+j)^\gamma)\\
 \ll & \,\, X^{d+\eps}\bigg(\frac X{H_0}
 +H_0^{1/2}X^{\gamma/2}+H_0^{-1/2}X^{1-\gamma/2}\bigg)
 \ll X^{1-\eta+\eps}.
\end{align*}
On replacing $h$ by $-h$, the weight accompanying $e(hn^\gamma)$,
apart from the bounded factor $hc_{-h}/\gamma$, is
\begin{equation*}
V_h(x)=\frac{x^d}h\big(e(h((x+1)^\gamma-x^\gamma))-1\big).
\end{equation*}
Since $(x+1)^\gamma-x^\gamma\ll X^{-d}$ and its derivative is
$O(X^{-1-d})$, we have $|V_h(x)|+X|V_h'(x)|\ll1$ on $[X,2X]$.
For $A_h(y)=\sum_{n\in I,\,n\leqslant y}\Lambda(n)\chi(n)e(\alpha n^k+hn^\gamma)$,
partial summation bounds the contribution of each $\mathcal H_\pm(H)$ by
\begin{equation*}
\ll\sum_{h\in\mathcal H_\pm(H)}|A_h(2X)|
+\frac1X\int_X^{2X}\sum_{h\in\mathcal H_\pm(H)}|A_h(y)|\,\dd y.
\end{equation*}
This gives \eqref{eq:u-vaaler} with a common interval for all $h$ in each block.
\end{proof}

\begin{lemma}\label{lem:perturbU}
Let $0<\gamma<1$, $k\geqslant3$ and $I\subset(L,2L]$ be an interval.
For real $A,B,C$ with $C\ne0$ put
\begin{equation*}
V=L^{-1}\sum_{n\in I}e(An^k+Bn+Cn^\gamma),\qquad G=|C|L^\gamma.
\end{equation*}
\begin{enumerate}
\item[{\rm(i)}] For $j=k-1$ and integers $1\leqslant R\leqslant L$ we have
\begin{equation}\label{eq:u-diff}
|V|^{2^j}\ll R^{-1}+\frac{\sqrt{G(R/L)^j}}L+\frac1{\sqrt{G(R/L)^j}}.
\end{equation}
\item[{\rm(ii)}] Suppose that $k\geqslant7$, $X^{0.95}\leqslant G\leqslant X^{1.001}$,
$X^{0.45}\ll L\leqslant 2X$ and $\rho=1/4$. Then
\begin{equation}\label{eq:u-pert}
V\ll X^{-\rho/(k(k-1))+\eps}.
\end{equation}
If $L\gg X^{2/3}$ we may take $\rho=1/3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\Delta_r f(x)=f(x+r)-f(x)$. For (i) apply van der Corput's
inequality $j$ times with shifts at most $R$, using Cauchy's inequality
between successive applications. This gives
\begin{equation*}
|V|^{2^j}\ll R^{-1}
+\frac1{LR^j}\sum_{1\leqslant r_1,\dots,r_j\leqslant R}
\bigg|\sum_{n\in I_{\mathbf r}}
 e\big(\Delta_{r_j}\cdots\Delta_{r_1}(An^k+Bn+Cn^\gamma)\big)\bigg|,
\end{equation*}
where $I_{\mathbf r}=\{x\in I:x+r_1+\cdots+r_j\in I\}$.
The polynomial left after differencing has degree at most one.
By repeated integration the second derivative of the remaining term
has modulus $\asymp G r_1\cdots r_j/L^{j+2}$.
The second derivative estimate and $\sum_{r\leqslant R}r^{\pm1/2}\ll R^{1\pm1/2}$
now give \eqref{eq:u-diff}.

For (ii) let $H=\lfloor LX^{-1.01/k}\rfloor$. In either range of $L$
we have $H\gg X^\rho$. Take coprime $a,q$ with
\begin{equation*}
1\leqslant q\leqslant H^k X^{-\rho},\qquad
|qA-a|\leqslant X^\rho H^{-k}.
\end{equation*}
Suppose first that $q\geqslant X^\rho$. Split $I$ into intervals of length
at most $H$. On each such interval expand $Cx^\gamma$ to degree $k-1$ about
the left endpoint. The total variation of the remainder is
$O(G(H/L)^k)=O(1)$. Partial summation and \cite[Theorem 5]{Bourgain}
give, with $\omega=1/(k(k-1))$,
\begin{equation*}
V\ll X^\eps(q^{-1}+H^{-1}+qH^{-k})^\omega\ll X^{-\rho\omega+\eps}.
\end{equation*}
Indeed, translation preserves the leading coefficient $A$, and the bound
$U(q^{-1}+U^{-1}+qU^{-k})^\omega$ for a partial sum of length $U$ is
increasing in $U$.

Suppose next that $q<X^\rho$ and put $\beta=A-a/q$.
Thus $|q\beta|L^k\ll X^{1.01+\rho}$. Apply van der Corput's inequality
to the original sum with shifts $qr$, $1\leqslant r\leqslant R$,
where $R=\lfloor LX^{-0.10}/q\rfloor\gg X^{0.10}$. Since
$\Delta_{qr}(an^k/q)$ is integral and $\Delta_{qr}(Bn)$ is constant, we get
\begin{equation}\label{eq:u-shift}
|V|^2\ll X^{-0.06}+
\frac1{LR}\sum_{RX^{-0.06}\leqslant r\leqslant R}
\bigg|\sum_{n,\,n+qr\in I} e(g_r(n))\bigg|,\qquad
g_r(x)=\Delta_{qr}(\beta x^k+Cx^\gamma).
\end{equation}
For these $r$ put $v=qr/L$ and $U_b(z)=\int_0^1(z+vw)^b\,\dd w$.
With $(b)_4=b(b-1)(b-2)(b-3)$, we have
\begin{equation*}
L^3g_r'''(Lz)=v\big((k)_4\beta L^k U_{k-4}(z)
 +(\gamma)_4 C L^\gamma U_{\gamma-4}(z)\big).
\end{equation*}
On $1\leqslant z\leqslant2$ we have $U_{k-4}(z)\asymp1$ and
$(U_{\gamma-4}/U_{k-4})'(z)=(\gamma-k)z^{\gamma-k-1}+O(v)$.
Consequently $L^3g_r'''(Lz)/U_{k-4}(z)$ has derivative of modulus
$\asymp vG\gg X^{0.79}$. Its absolute value is
\begin{equation*}
\ll (R/L)|q\beta|L^k+X^{-0.10}G\ll X^{1.25}.
\end{equation*}
The part where this absolute value is at most $X^{0.60}$ contains
$O(LX^{-0.19}+1)$ integers $n=Lz$. The remaining integers lie in
$O(\log X)$ intervals on each of which $L^3|g_r'''(x)|\asymp D$
for some $X^{0.60}\ll D\ll X^{1.25}$.
On any such interval $I'$ the third derivative estimate gives
\begin{equation*}
L^{-1}\sum_{n\in I'}e(g_r(n))
\ll (D/L^3)^{1/6}+D^{-1/6}\ll X^{-1/60}.
\end{equation*}
This follows also by differencing with shifts up to $\lfloor LD^{-1/3}\rfloor$
and applying the second derivative estimate. Hence \eqref{eq:u-shift}
gives $V\ll X^{-1/120+\eps}$, which suffices since
$\rho/(k(k-1))\leqslant1/126$.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:global}]
The assertion for $d=0$ is immediate. For $d>0$ set
\begin{equation*}
b_k=\begin{cases}
1/(3\cdot 2^k),&3\leqslant k\leqslant6,\\
1/(8k(k-1)),&k\geqslant7 .
\end{cases}
\end{equation*}
We have $\tau_k/(2k+1)<b_k$. For $3\leqslant k\leqslant10$ this follows
by substitution, and for larger $k$ it follows from $\tau_k<2/k^2$.
Choose $0<\eta<10^{-4}$ such that $d+3\eta<b_k$. We shall prove that
for every interval $J\subset(X,2X]$ and every $1\leqslant|h|\leqslant X^{d+\eta}$,
\begin{equation}\label{eq:u-h}
\sum_{n\in J}\Lambda(n)e(\alpha n^k+hn^\gamma)\ll X^{1-b_k+\eps}.
\end{equation}

With $Z=(2X)^{1/3}$, Heath-Brown's identity \cite{HBidentity} gives, for $n\leqslant2X$,
\begin{equation}\label{eq:u-hb}
\Lambda(n)=\sum_{\ell=1}^3(-1)^{\ell-1}\binom3\ell
\sum_{\substack{m_1\cdots m_\ell n_1\cdots n_\ell=n\\m_1,\ldots,m_\ell\leqslant Z}}
\mu(m_1)\cdots\mu(m_\ell)\log n_1 .
\end{equation}
Divide each range into dyadic intervals $(K_j,2K_j]$, retaining the restrictions
$m_i\leqslant Z$. Thus $\prod_jK_j\asymp X$. Combining several factors gives
coefficients $\ll X^\eps$ by the divisor bound, and the product lies in
$O(1)$ dyadic intervals.

\smallskip
\noindent{\it Type I sums.}
If some $K_j=L\geqslant X^{0.45}$, its coefficient is $1$ or $\log n$.
Fixing the other variables, with product $y$, and applying partial summation,
we need to estimate $V$ in Lemma \ref{lem:perturbU} with
\begin{equation*}
A=\alpha y^k,\qquad B=0,\qquad C=hy^\gamma,\qquad
G\asymp F=|h|X^\gamma .
\end{equation*}
For $3\leqslant k\leqslant6$, take $j=k-1$ and
$R=\lfloor L(X^{0.45}/F)^{1/j}\rfloor$. Since $X^\gamma\leqslant F\leqslant X^{1+\eta}$,
we have $X^{0.17}\ll R\leqslant L$. Hence
\begin{equation*}
|V|^{2^j}\ll X^{-0.17}+X^{0.225}/L+X^{-0.225}\ll X^{-0.17}.
\end{equation*}
For $k\geqslant7$ we have $X^{0.95}\leqslant G\leqslant X^{1.001}$ for
large $X$, so \eqref{eq:u-pert} with $\rho=1/4$ yields $V\ll X^{-2b_k+\eps}$.
Since $0.17/2^{k-1}>1/(3\cdot2^k)$, summing over $y$ proves the required bound
for the Type I sums.

\smallskip
\noindent{\it Type II sums.}
Suppose that $\max_j K_j<X^{0.45}$. Since at most two $K_j$ exceed
$Z$, we have
\begin{equation*}
 \prod_{K_j\leqslant Z}K_j\gg X^{1-2(0.45)}=X^{0.10}.
\end{equation*}
Take a factor in $[X^{0.10},Z]$ if one exists. Otherwise multiply
successive factors below $X^{0.10}$ until their product reaches
$X^{0.10}$ or none remain. The product lies between a constant
multiple of $X^{0.10}$ and $X^{0.20}$. Grouping the selected
variables into $y$ and the others into $x$, we obtain
\begin{equation*}
\mathcal B_h=\sum_{L<x\leqslant2L}a_x
\sum_{\substack{Y<y\leqslant2Y\\xy\in J}}b_y
 e(\alpha x^ky^k+hx^\gamma y^\gamma),
\end{equation*}
where
\begin{equation*}
a_x,b_y\ll X^\eps,\qquad LY\asymp X,\qquad
X^{0.10}\ll Y\ll X^{1/3},\qquad L\gg X^{2/3}.
\end{equation*}
Cauchy's inequality and expansion of the square give
\begin{equation}\label{eq:u-cs}
X^{-2}|\mathcal B_h|^2\ll X^\eps\bigg(Y^{-1}
+Y^{-2}\sum_{\substack{Y<y,y'\leqslant2Y\\y\ne y'}}|V_{y,y'}|\bigg),
\end{equation}
where $V_{y,y'}$ is $V$ of Lemma \ref{lem:perturbU} with
\begin{equation*}
I=(L,2L]\cap(J/y)\cap(J/y'),\quad
A=\alpha(y^k-y'^k),\quad B=0,\quad C=h(y^\gamma-y'^\gamma).
\end{equation*}
Thus $G\asymp Fv$ with $v=|y-y'|/Y$.

For $3\leqslant k\leqslant6$ take $R=\lfloor L(X^{2/3}/F)^{1/j}\rfloor$,
$j=k-1$. Then $R\gg X^{0.49}$ and \eqref{eq:u-diff} gives
\begin{equation*}
|V_{y,y'}|^{2^j}\ll X^{-0.49}+X^{1/3}v^{1/2}/L+X^{-1/3}v^{-1/2}
\ll X^{-1/3}v^{-1/2}.
\end{equation*}
Hence
\begin{align*}
 X^{-2}|\mathcal B_h|^2
 \ll & \,\, X^\eps\bigg(Y^{-1}+X^{-2b_k}Y^{-1}
 \sum_{1\leqslant l\leqslant Y}(Y/l)^{1/2^k}\bigg)\\
 \ll & \,\, X^\eps(X^{-0.10}+X^{-2b_k}).
\end{align*}
For $k\geqslant7$ the terms with $G<X^{0.95}$
contribute $\ll X^{0.95}/F\ll X^{0.95-\gamma}$ to the parentheses in \eqref{eq:u-cs},
since $0<|y-y'|\ll YX^{0.95}/F$. For the remaining terms \eqref{eq:u-pert}
with $\rho=1/4$ gives $V_{y,y'}\ll X^{-2b_k+\eps}$. Since
$\gamma-0.95>2b_k$ in this range, we again obtain
$\mathcal B_h\ll X^{1-b_k+\eps}$. This proves \eqref{eq:u-h} after summing
over the dyadic intervals and adjusting $\eps$.

Applying Lemma \ref{lem:vaaler} with $\chi=1$, we obtain a bound
$\ll X^{1-\eta+\eps}+X^{1-b_k+d+\eta+\eps}$ on every interval $I\subset(X,2X]$
for the difference with logarithmic weights. Partial summation removes
$\log p$. Taking $\eps<\eta/2$ and summing over dyadic intervals proves
\eqref{eq:u-global} and its logarithmically weighted version.
\end{proof}

\section{A comparison in arithmetic progressions}\label{sec:ap}

For the major arcs we restrict the moduli to $q\leqslant X^{c_0}$
and allow $\gamma$ to range over $(\gamma_0,1]$. In the Type I$'$
sums we expand the character in additive characters and use the
uniformity of the estimate of Rivat and Sargos in the linear term.

\begin{proposition}\label{prop:ap}
Let $\gamma_0<\gamma\leqslant1$. There exist $c_0,\delta>0$, depending
only on $\gamma$, such that
\begin{equation}\label{eq:p-ap}
\sum_{\substack{p\in I\\p\equiv b\pmod q}}
\bigg(\frac{p^{1-\gamma}}{\gamma}\mathds{1}_{\PP_\gamma}(p)-1\bigg)
\log p\ll X^{1-\delta}
\end{equation}
uniformly for $I\subset(X,2X]$, $q\leqslant X^{c_0}$ and $(b,q)=1$.
\end{proposition}

\begin{proof}
We can suppose that $0<d=1-\gamma<391/2817$. By character orthogonality
and Lemma \ref{lem:vaaler} with $\alpha=0$, it suffices to prove that
for some $\eta,\delta_1>0$,
\begin{equation}\label{eq:p-lambda}
\sum_{h\sim H}c_h\sum_{n\in J}\Lambda(n)\chi(n)e(hn^\gamma)
\ll qX^{1-\delta_1},
\end{equation}
uniformly for $J\subset(X,2X]$, $1/2\leqslant H\leqslant X^{d+\eta}$,
$|c_h|\leqslant1$ and characters $\chi$ modulo $q$. We may take
$H=1/2$ for $h=1$ and set $c_h=0$ outside the required interval.
Negative frequencies follow by conjugation.

Apply \eqref{eq:u-hb} with $3$ replaced by $5$ and $Z=(2X)^{1/5}$.
Following the splitting argument of \cite[Lemme 2]{RS}, write
$\prod_j K_j\asymp X$ for the product of the dyadic parameters.
A subproduct in $[X^{3/20},X^{3/10}]$ gives a Type II sum.
If there is none, successive multiplication of the factors below
$X^{3/20}$ gives
\begin{equation*}
 \prod_{K_j<X^{3/20}}K_j<X^{3/20},\qquad
 \prod_{K_j>X^{3/10}}K_j\gg X^{17/20}.
\end{equation*}
At most three factors occur in the second product, each with
coefficient $1$ or $\log n$ before insertion of $\chi$.
For one or two factors take the longest. For three take the least
integer, resolving ties by the order of the indices. Thus the length
$N$ of the selected variable $n$ satisfies
\begin{equation*}
 \begin{array}{ll}
 \mathrm{Type~I}: & N\gg X^{17/40},\\
 \mathrm{Type~I}': & X^{3/10}\ll N\ll X^{1/3},\\
 \mathrm{Type~II}: & X^{3/20}\ll N\ll X^{3/10}.
 \end{array}
\end{equation*}
Collecting the other factors into $m$, we obtain sums of the form
\begin{equation}\label{eq:p-triple}
\mathcal B=\sum_{h\sim H}c_h\sum_{m\sim M}a_m
\sum_{n\sim N}b_n e\big(h(mn)^\gamma+\xi n\big),
\qquad MN\asymp X,\quad |a_m|,|b_n|\leqslant1.
\end{equation}
For each factorization of $m$, the product restriction and,
in Type I$'$, the ordering of the factors restrict $n$ to an interval
$I_m\subset(N,2N]$. We use
\begin{equation*}
\mathds{1}_{I_m}(n)=\int_{\T}e(n\beta)
\sum_{v\in I_m\cap\Z}e(-v\beta)\,\dd\beta
\qquad(n\in\Z)
\end{equation*}
and
\begin{equation*}
 \int_\T\sup_{I_m}\bigg|\sum_{v\in I_m\cap\Z}e(-v\beta)\bigg|\dd\beta
 \ll\int_\T\min(N,\|\beta\|^{-1})\dd\beta\ll\log(2N).
\end{equation*}
Partial summation removes $\log n$ when present. After division by the common majorant $\min(N,\|\beta\|^{-1})$,
the coefficients for each $m$ sum to $O(X^\eps)$ by the divisor bound.
In Type II we absorb the characters and the linear twist into the
coefficients. In Types I and I$'$ we expand $\chi(n)$ in additive
characters modulo $q$, at a cost of at most $q$. Thus $b_n=1$ in
these two cases and the estimates must be uniform in $\xi$.

\smallskip
\noindent{\it Type II sums.}
Put $y=\log N/\log X$. We first treat \eqref{eq:p-triple} when
\begin{equation}\label{eq:p-small}
X^{3/20}\ll N\leqslant X^{1-5d-\omega},\qquad N\ll X^{1/3},
\end{equation}
where $\omega>0$ is sufficiently small. Since $5d<7/10$, this includes
the full Type II range. Put $F=HX^\gamma$ and
$t(h,n)=hn^\gamma/(HN^\gamma)$. We use the spacing bound
\begin{equation*}
\#\{h,h'\sim H,\ n,n'\sim N:|t(h,n)-t(h',n')|\leqslant v\}
\ll X^\eps\big(vH^2N^2+HN\big).
\end{equation*}
In fact $|h/h'-(n'/n)^\gamma|\ll v$. When the reduced denominators
are of orders $U,V$, the two sets of distinct values have spacings
$\gg U^{-2}$ and $\gg V^{-2}$, and multiplicities $\ll H/U$ and
$\ll N/V$. The contribution is at most
\begin{equation*}
\ll \frac{HN}{UV}\big(vU^2V^2+\min(U^2,V^2)\big).
\end{equation*}
Summation over $U,V$ gives the assertion.

Choose $0<\lambda<\min\{\omega/2,3/20-d\}$ and put
$Q=\lfloor X^{y-d-\lambda}\rfloor$. Divide the range of $t(h,n)$
into $O(Q)$ intervals of length $1/Q$. Applying Cauchy's inequality
over the intervals and $m$, and expanding the squares, we obtain
\begin{equation*}
\frac{|\mathcal B|^2}{(HX)^2}\ll
\frac{Q}{(HN)^2}
\sum_{|t(h,n)-t(h',n')|\leqslant1/Q}
\frac1M\bigg|\sum_{m\sim M}
 e\big((hn^\gamma-h'n'^\gamma)m^\gamma\big)\bigg|.
\end{equation*}
For a difference of order $v>1/F$, the last normalized sum is
$\ll(Fv)^{1/2}/M+(Fv)^{-1/2}$ by the second derivative test.
Use also the trivial bound $O(1)$ for the contribution of the term
$HN$ in the spacing estimate and for differences $\leqslant1/F$.
Summing over dyadic $v$, since $Q<F$, gives
\begin{equation*}
\frac{|\mathcal B|^2}{(HX)^2}\ll X^\eps
\bigg(\frac Q{HN}+\frac1M\sqrt{\frac FQ}+\sqrt{\frac QF}\bigg).
\end{equation*}
After multiplication by $H^2$ the three exponents of $X$ are at most
\begin{equation*}
-\lambda+\eta,\qquad
\frac{5d+y-1+\lambda+5\eta}{2},\qquad
\frac{3d+y-1-\lambda+3\eta}{2}.
\end{equation*}
These are all negative for $\eta$ sufficiently small by \eqref{eq:p-small}.

\smallskip
\noindent{\it Type I$'$ sums.}
For $H\leqslant1$ the preceding Cauchy estimate with
$Q=\lfloor X^{1/10}\rfloor$ gives
\begin{equation*}
 X^{-2}|\mathcal B|^2\ll X^\eps
 \big(X^{-1/5}+X^{9/20-2/3}+X^{1/20-\gamma/2}\big).
\end{equation*}
Let $H>1$. If $\gamma>13/15$, take $\omega$ so small that $1-5d-\omega>1/3$.
Then \eqref{eq:p-small} suffices. Suppose that
$\gamma_0<\gamma\leqslant13/15$ and $N>X^{5\gamma-4-\omega}$.
We use the estimate (2) in \cite[Lemme 4]{RS}, proved in
\cite[\S\S6--11]{RS}. Writing $x=MN$, this gives, for some
$\kappa,\omega_0>0$ depending on $\gamma$,
\begin{equation*}
\sum_{m\sim M}\bigg|\sum_{h\sim H}\sum_{n\sim N}
c_h e\big(h(mn)^\gamma+\xi n\big)\bigg|\ll x^{1-2\kappa}
\end{equation*}
uniformly for $\xi\in\R$, $H\leqslant x^{d+\kappa}$ and
$x^{5\gamma-4-\omega_0}\leqslant N\leqslant x^{1/3}$.
The last restriction in their proof is
$(939\gamma-761)/143>1/3$, which is exactly $\gamma>\gamma_0$.
In Type I$'$ we have $n^2\leqslant m$. For $m\sim M$ subdivide
the $n$-range downwards from $\sqrt{2M}$ before completion. Then
\begin{equation*}
 2N\leqslant\sqrt{2M},\qquad N^3\leqslant MN=x .
\end{equation*}
Taking $\omega<\omega_0$ and $\eta<\kappa$ proves
the required estimate.

\smallskip
\noindent{\it Type I sums.}
First let $X^{17/40}\ll N\leqslant X^{57/100}$. Put
$Y=\min(M,N)$, $L=\max(M,N)$ and $z=\log Y/\log X$.
Absorb the twist into the coefficients. In \cite[Lemma 2.2]{RW}
take the powers $(\gamma,1,\gamma)$ and the lengths and phase parameter
\begin{equation*}
 (L,H,Y),\qquad H(LY)^\gamma .
\end{equation*}
For $H\leqslant1$ fix $h$ and use $(L,2,Y)$ and $(2h/3)(LY)^\gamma$,
retaining only the index $3$ in the second variable. The five terms of that lemma have exponents at
most
\begin{equation*}
\frac{19+22d+7z}{26},\quad
\frac{3+3d+z}{4},\quad
\frac{11+18d+7z}{18},\quad
1+\frac{3d-z}{4},\quad
\frac12+d
\end{equation*}
up to $O(\eta+\eps)$. Each is strictly less than one, since
$17/40+O(1/\log X)\leqslant z\leqslant1/2+O(1/\log X)$ and
$3d<17/40$. For $N\geqslant X^{13/20}$ the second derivative test
in $n$ gives
\begin{equation*}
\mathcal B\ll HX\bigg(\frac{(HX^\gamma)^{1/2}}N
 +(HX^\gamma)^{-1/2}\bigg).
\end{equation*}
This suffices since $d<3/20$.

It remains to deal with $X^{57/100}<N<X^{13/20}$. We follow the
differencing and transformation argument of \cite[\S4]{LGG}.
For a fixed $h$ denote the double sum in \eqref{eq:p-triple}
by $\mathcal B_h$ and put $F_h=hX^\gamma$, $Q=\lfloor X^{7/25}\rfloor$.
Cauchy's inequality over $m$ and van der Corput's inequality in $n$
give
\begin{align*}
X^{-2}|\mathcal B_h|^2
 \ll & \,\, Q^{-1}+\frac1{QX}\sum_{1\leqslant r\leqslant Q}|U_r|,\\
U_r = & \,\, \sum_{N<n\leqslant2N-r}\sum_{m\sim M}
 e\big(hm^\gamma D_r(n)\big),\qquad
D_r(n)=(n+r)^\gamma-n^\gamma.
\end{align*}
The factor $e(r\xi)$ has modulus one. Put $A=rF_h/N$.
For $g_n(x)=hx^\gamma D_r(n)$ we have
$|g_n^{(j)}(x)|\asymp A M^{-j}$ for $1\leqslant j\leqslant4$
and $x\sim M$. The transformation formula \cite[Lemma 3.6]{GK}
in the form of \cite[\S7]{RS} gives
\begin{equation*}
\sum_{m\sim M}e(g_n(m))=
\sum_{g_n'(2M)\leqslant\nu\leqslant g_n'(M)}
\frac{e(g_n(x_\nu)-\nu x_\nu-1/8)}{|g_n''(x_\nu)|^{1/2}}
+O\big(\log X+MA^{-1/2}\big),
\end{equation*}
where $g_n'(x_\nu)=\nu$. The integers $\nu$ have order $A/M$.
For each $\nu$ the range of $n$ is an interval and
\begin{equation*}
g_n(x_\nu)-\nu x_\nu
=d\gamma^{\gamma/d}h^{1/d}\nu^{-\gamma/d}D_r(n)^{1/d},
\qquad |g_n''(x_\nu)|^{-1/2}
=\bigg(\frac{x_\nu}{d\nu}\bigg)^{1/2}.
\end{equation*}
The amplitude is monotone in $n$ and $\ll M/\sqrt A$.
Writing $n=Nz_1$, we have
\begin{equation*}
D_r(Nz_1)^{1/d}
=(\gamma r)^{1/d}N^{-1}\bigg(
 \int_0^1(z_1+vr/N)^{\gamma-1}\,\dd v\bigg)^{1/d}.
\end{equation*}
The last factor converges to $z_1^{-1}$ with two derivatives on $[1,2]$
uniformly for $r\leqslant Q$. The transformed phase consequently
has second derivative in $n$ of modulus $\asymp A/N^2$.
Partial summation and the second derivative test yield
\begin{align*}
U_r \ll & \,\, \frac AM\frac M{\sqrt A}
  \bigg(\sqrt A+\frac N{\sqrt A}\bigg)
  +N\bigg(\log X+\frac M{\sqrt A}\bigg)\\
 \ll & \,\, A+N\log X+X A^{-1/2}.
\end{align*}
It follows that
\begin{equation*}
X^{-2}|\mathcal B_h|^2\ll X^\eps
\bigg(Q^{-1}+\frac{QF_h}{XN}+\frac NX+
\sqrt{\frac N{QF_h}}\bigg).
\end{equation*}
On summing over $h\sim H$, the four contributions to
$|\mathcal B|^2/X^2$ have exponents at most
\begin{equation*}
2d-\frac7{25},\qquad 2d+\frac7{25}-\frac{57}{100},\qquad
2d-\frac7{20},\qquad 2d+\frac12\bigg(\frac{13}{20}-\frac7{25}-1\bigg)
\end{equation*}
up to $O(\eta+\eps)$. All are negative since $2d<7/25$.
Choosing $\eta$ and then $\eps$ sufficiently small gives
\eqref{eq:p-lambda}. Finally take $c_0<\delta_1/2$ and absorb the
dyadic sums in Lemma \ref{lem:vaaler} to obtain \eqref{eq:p-ap}.
\end{proof}

\section{A Weyl sum estimate by two centred differences}\label{sec:centre}

After two centred differences the coefficients of the two highest powers
depend on $hg$ and $hg(h^2+g^2)$, respectively. We use both coefficients
to estimate the multiplicities in a dissection of the coefficient space.
A Fej\'er kernel in the leading coefficient then permits the use of
Davidson and Wooley's estimate for the inhomogeneous system.

\begin{proposition}\label{prop:centre}
Assume weak Bombieri--Lang over $\mathbb Q$. Let $6\leqslant k\leqslant10$
and $X\geqslant2$. Uniformly for $\alpha\in\R$, we have
\begin{equation}\label{eq:a-weyl}
\sum_{1\leqslant x\leqslant X}e(\alpha x^k)
\ll X^{1+\eps}\big(X^{-\tau_k}+R_X(\alpha)^{-1/k}\big).
\end{equation}
\end{proposition}

\begin{proof}
Write $S$ for the sum in \eqref{eq:a-weyl} and put
\begin{equation*}
d=k-2,\qquad \mathcal J=\{1\leqslant j\leqslant d:j\equiv d\pmod2\},
\qquad L=\sum_{\substack{j\in\mathcal J\\ j<d}}j,\qquad r=L+2.
\end{equation*}
Thus $4r=16,24,32,44,56$ for $k=6,7,8,9,10$, respectively, so that
$\tau_k=1/(4r)$. Put $R=R_X(\alpha)$. When $R\leqslant X$, it follows
from \cite[(10.2)]{DWweyl} that
\begin{equation*}
S\ll XR^{-1/k}+X^\eps R^{1/2}.
\end{equation*}
Let $c_k>0$ be a sufficiently small constant. If $R\geqslant c_kX^2$,
Dirichlet's theorem gives coprime integers $a,q$ with
\begin{equation*}
1\leqslant q\leqslant \lceil 2c_k^{-1}X^{k-2}\rceil,\qquad
|q\alpha-a|\leqslant c_k X^{2-k}/2,\qquad
|q\alpha-a|\leqslant q^{-1}.
\end{equation*}
Then $q\geqslant c_kX^2/2$, and \cite[Proposition~12.1]{DWweyl}
with $H=1$ yields
\begin{equation*}
|S|^{8r}\ll X^{8r+\eps}(q^{-1}+X^{-2}+qX^{-k})
\ll X^{8r-2+\eps}.
\end{equation*}
We may therefore suppose that $X<R<c_kX^2$. Choose $q\geqslant1$
and $a\in\Z$ such that
\begin{equation}\label{eq:a-minimum}
\delta=q\alpha-a,\qquad R=q+X^k|\delta|.
\end{equation}
By minimality, $(a,q)=1$.

Put $M=\lfloor X\rfloor$ and $\Delta_h F(x)=F(x+h)-F(x)$.
Expanding $|S|^2$ by differences $h$, applying Cauchy's inequality in $h$
and differencing once more, we obtain
\begin{equation}\label{eq:a-diff}
|S|^4\ll X^3+X\sum_{(h,g)\in\mathcal H}
\bigg|\sum_{x\in I_{h,g}}e\big(\alpha\Delta_g\Delta_h x^k\big)\bigg|,
\end{equation}
where $\mathcal H$ consists of the integer vectors $(h,g)$ with
$|h|,|g|<M$ and $hg(h^2-g^2)\ne0$, and $I_{h,g}$ is given by
$1\leqslant x,x+h,x+g,x+h+g\leqslant M$. The $O(X)$ omitted vectors
contribute $O(X^3)$ in \eqref{eq:a-diff}. On writing $z=2x+h+g$ we have
\begin{equation*}
\alpha\Delta_g\Delta_h x^k
=2^{2-k}\alpha
\sum_{\substack{u,v\geqslant1,\ u,v\ {\rm odd}\\u+v\leqslant k}}
\frac{k!h^ug^vz^{k-u-v}}{u!v!(k-u-v)!}.
\end{equation*}
Denote the coefficients of $z^j$, reduced modulo one, by
$\theta_j=\theta_j(h,g)$ for $j\in\mathcal J$, and put
$\vec\theta=(\theta_j)_{j\in\mathcal J}$. In particular, with
$m=hg$ and $n=h^2+g^2$, we have modulo one
\begin{equation}\label{eq:a-coeff}
\theta_d=2^{2-k}k(k-1)\alpha m,\qquad
\theta_{d-2}=2^{2-k}\frac{k!}{6(k-4)!}\alpha mn.
\end{equation}

For $\vec\beta\in\T^{\mathcal J}$ and $\xi\in\T$, write
\begin{equation*}
E(\vec\beta,\xi)=
\sum_{1\leqslant z\leqslant2M}
e\bigg(\xi z+\sum_{j\in\mathcal J}\beta_j z^j\bigg).
\end{equation*}
The values of $z$ in \eqref{eq:a-diff} form a progression of common
difference two in $[1,2M]$. By orthogonality the inner sum in modulus is
at most
\begin{equation*}
\int_{\T}\min\{M,(2\|2\xi\|)^{-1}\}
|E(\vec\theta,\xi)|\,\mathrm d\xi .
\end{equation*}
The integral of the kernel is $O(\log(2X))$. It suffices to show that
\begin{equation}\label{eq:a-target}
\sum_{(h,g)\in\mathcal H}|E(\vec\theta(h,g),\xi)|
\ll X^{3-1/r+\eps}
\end{equation}
uniformly in $\xi$.

\smallskip
\noindent{\it The multiplicities.}
Divide the $j$th coordinate of $\T^{\mathcal J}$ into
$\lceil X^j\rceil$ equal half-open intervals. For each resulting box $Q$
let $M_Q$ count the vectors $(h,g)\in\mathcal H$ with
$\vec\theta(h,g)\in Q$. We claim that
\begin{equation}\label{eq:a-multiplicity}
\sum_Q M_Q^{2r/(2r-1)}\ll X^{2+\eps}.
\end{equation}
Suppose that $(h,g)$ and $(h',g')$ give points in the same box.
Use primes to denote the quantities corresponding to $(h',g')$.
Taking $C=k!$ in \eqref{eq:a-coeff}, we obtain
\begin{equation*}
\|C\alpha(m-m')\|\ll X^{-d},\qquad
\|C\alpha m(n-n')\|\ll X^{2-d},
\end{equation*}
since $m(n-n')=mn-m'n'-n'(m-m')$ and $n'\ll X^2$.
For $(T,b)=(m-m',d)$ or $(m(n-n'),d-2)$ we thus have
$|T|\ll X^{k-b}$ and $|C\alpha T-u|\ll X^{-b}$ for some integer $u$.
By \eqref{eq:a-minimum},
\begin{equation*}
|CaT-qu|\ll qX^{-b}+|\delta T|\ll RX^{-b}<1,
\end{equation*}
provided that $c_k$ is sufficiently small, since $b\geqslant2$.
It follows that $q\mid CT$ and $|\delta T|\ll qX^{-b}$.
If $R>2q$ we use $|\delta|>R/(2X^k)$, and if $R\leqslant2q$
we use the trivial estimate for $T$. In either case,
\begin{equation}\label{eq:a-separation}
|m-m'|\ll X^2q/R,\qquad |m(n-n')|\ll X^4q/R.
\end{equation}

For either choice of sign put $v=h\pm g$, $v'=h'\pm g'$
and $q_1=q/(q,Cm)$. Since $v^2=n\pm2m$, the divisibilities above
give $v'^2\equiv v^2\pmod {q_1}$. Furthermore, \eqref{eq:a-separation}
gives
\begin{equation*}
\big||v'|-|v|\big|\leqslant\frac{|v'^2-v^2|}{|v|}
\ll\frac{X^4q}{R|mv|}.
\end{equation*}
The number of roots modulo $p^a$ of $y^2\equiv v^2\pmod {p^a}$
is at most $4(p^a,v)$. Indeed, if $p^a\mid v^2$ it is
$p^{\lfloor a/2\rfloor}$, and otherwise one divides out the square
of the $p$-part of $v$ and uses the bound of four for the number of
unit roots. Hence there are $O(X^\eps(q,v))$ possible residue classes
modulo $q_1$. Put
\begin{equation*}
U_w=2X(q,w)/|w|\qquad(0<|w|\leqslant2X).
\end{equation*}
Counting the integers in these classes, we find that the number
of choices for $v'$ is
\begin{equation*}
\ll X^\eps(q,v)\bigg(1+\frac{X^4(q,m)}{R|mv|}\bigg)
\ll X^\eps U_vU_hU_g,
\end{equation*}
where we have used $R>X$ and $(q,m)\leqslant(q,h)(q,g)$.
As $h'+g'$ and $h'-g'$ determine $h',g'$, we get
\begin{equation*}
M_Q\ll X^\eps U_{h+g}U_{h-g}U_h^2U_g^2
\qquad(\vec\theta(h,g)\in Q).
\end{equation*}
Now
\begin{equation*}
\sum_{0<|w|\leqslant2X} U_w
\ll X\sum_{l\mid q}\sum_{1\leqslant j\leqslant2X/l}j^{-1}
\ll X^{1+\eps}.
\end{equation*}
Each of the forms $h+g,h-g,h,g$ takes any given value at most
$O(X)$ times on $\mathcal H$. Summing $M_Q^{1/(2r-1)}$ over
$(h,g)\in\mathcal H$ and applying H\"older's inequality now gives
\eqref{eq:a-multiplicity}, since $6/(2r-1)\leqslant1$.

\smallskip
\noindent{\it A mean value with a Fej\'er kernel.}
Put
\begin{equation*}
q_0=2^{k-2}q,\qquad U=\bigg\lfloor\frac{X^d}{8k(k-1)R}\bigg\rfloor,
\qquad W(\lambda)=\frac1{U^2}\bigg|\sum_{1\leqslant v\leqslant U}
 e(vq_0\lambda)\bigg|^2.
\end{equation*}
We may take $X$ sufficiently large, so that $U\asymp X^d/R$.
By \eqref{eq:a-coeff} and \eqref{eq:a-minimum},
\begin{equation*}
\|q_0\theta_d\|\leqslant k(k-1)|m\delta|
\leqslant k(k-1)RX^{-d}\leqslant1/(8U).
\end{equation*}
Thus $W(\theta_d)\geqslant1/2$ throughout $\mathcal H$.
For fixed $\xi$ the nonnegative trigonometric polynomial
\begin{equation*}
V(\vec\beta)=W(\beta_d)|E(\vec\beta,\xi)|^{2r}
\end{equation*}
has degree $O_k(X^j)$ in $\beta_j$ for each $j\in\mathcal J$,
since $q_0U\ll X^d$. We have
\begin{equation}\label{eq:a-grid}
\sum_Q\sup_{\vec\beta\in Q}V(\vec\beta)
\ll X^{L+d}\int_{\T^{\mathcal J}}V(\vec\beta)\,\mathrm d\vec\beta .
\end{equation}
Indeed, put
\begin{equation*}
K_H(t)=2\mathcal F_{2H}(t)-\mathcal F_H(t).
\end{equation*}
We have $\widehat K_H(n)=1$ for $|n|\leqslant H$. Choose
$H_j\asymp_k X^j$ at least the degree of $V$ in $\beta_j$. For the
intervals $I$ in the $j$th coordinate,
\begin{equation*}
 \sum_I\sup_{t\in I}|K_{H_j}(t-u)|
 \ll\sum_I\sup_{t\in I}\frac{H_j}{(1+H_j\|t-u\|)^2}
 \ll X^j
\end{equation*}
uniformly in $u$. Convolution with $\prod_{j\in\mathcal J}K_{H_j}$
reproduces $V$, giving \eqref{eq:a-grid}.

For $u\in\Z$, let $N(2M;u)$ count the integer solutions with
$|z_i|\leqslant2M$ of
\begin{equation*}
\sum_{i=1}^r(z_i^j-z_{i+r}^j)=
\begin{cases}
0,&j\in\mathcal J,\ j<d,\\
u,&j=d.
\end{cases}
\end{equation*}
Expanding $W$ and applying orthogonality, we obtain
\begin{equation*}
\int_{\T^{\mathcal J}} V(\vec\beta)\,\mathrm d\vec\beta
\leqslant U^{-1}\sum_{|v|<U}N(2M;q_0v).
\end{equation*}
In fact the remaining factors involving $\xi$ have modulus one.
By \cite[Proposition~11.2]{DWweyl} there are nonnegative numbers
$B(u)$ such that
\begin{equation*}
N(2M;u)\ll X^{2r-L-d+\eps}+B(u),\qquad
\sum_{u\in\Z}B(u)\ll X^{r+\eps}.
\end{equation*}
Consequently \eqref{eq:a-grid} gives
\begin{align*}
\sum_Q\sup_{\vec\beta\in Q}V(\vec\beta)
 \ll & \,\, X^{L+d}\big(X^{2r-L-d+\eps}+U^{-1}X^{r+\eps}\big)\\
 \ll & \,\, X^{2r+\eps}+RX^{L+r+\eps}\ll X^{2r+\eps},
\end{align*}
since $R\ll X^2$ and $r=L+2$. Finally, by H\"older's inequality and
\eqref{eq:a-multiplicity},
\begin{align*}
\sum_{(h,g)\in\mathcal H}|E(\vec\theta(h,g),\xi)|
 \ll & \,\, \bigg(\sum_Q M_Q^{2r/(2r-1)}\bigg)^{1-1/(2r)}
\bigg(\sum_Q\sup_{\vec\beta\in Q}V(\vec\beta)\bigg)^{1/(2r)}\\
 \ll & \,\, X^{3-1/r+\eps}.
\end{align*}
This proves \eqref{eq:a-target}, and \eqref{eq:a-weyl} follows from
\eqref{eq:a-diff} on taking fourth roots.
\end{proof}

\section{A mean value estimate on the exceptional set}\label{sec:multi}

\begin{proposition}\label{prop:multi}
Assume weak Bombieri--Lang over $\mathbb Q$. Let $k\geqslant11$ and $B=k(k+1)$. For each fixed $t<t_k$
sufficiently close to $t_k$, there exists $u>\tau_k$ satisfying
\begin{equation*}
1+t<2-2u,\qquad (k+1)u<1,
\end{equation*}
such that, for every $\eps>0$,
\begin{equation}\label{eq:b-moment}
\int_{\substack{\alpha\in\T,\ R_X(\alpha)\geqslant X^{2-2u}\\
                 |f_X(\alpha)|>X^{-u}}}
 |f_X(\alpha)|^B\,\dd\alpha
 \ll X^{-k-1-t+\eps}.
\end{equation}
\end{proposition}

In the translations $n=z+ph$ of Davidson and Wooley
\cite[\S 13]{DWweyl}, we choose the primes $p$ separately for each
frequency. Lemma \ref{lem:prime-spacing} bounds the number of primes
excluded by rational approximations. Lemma \ref{lem:boxes} counts
coincidences of the coefficient vectors over all the frequencies.

\begin{lemma}\label{lem:prime-spacing}
Assume weak Bombieri--Lang over $\mathbb Q$.
Let $T\geqslant2$, $3\leqslant j\leqslant k$, $\beta\in\R$, $\Delta>0$ and let $\mathcal A$ be a set of primes
$p\sim T$ for which
\begin{equation*}
 |\beta-a_p/p^j|\leqslant\Delta,\qquad p\nmid a_p
\end{equation*}
with integers $a_p$. Then
\begin{equation}\label{eq:b-power}
 |\mathcal A|\ll T^\eps(1+T^{2j}\Delta)^{1/j}.
\end{equation}
\end{lemma}

\begin{proof}
We may suppose $\mathcal A\ne\varnothing$. Put
$\mathcal U=\{p_1^j+\cdots+p_j^j:p_1,\ldots,p_j\in\mathcal A\}$.
By Cauchy's inequality and \eqref{eq:dw} in degree $j$,
\begin{align*}
 |\mathcal A|^{2j}
 \leqslant & \,\, |\mathcal U|\int_\T
 \bigg|\sum_{p\in\mathcal A}e(\alpha p^j)\bigg|^{2j}\dd\alpha\\
 \ll & \,\, |\mathcal U|T^\eps|\mathcal A|^j.
\end{align*}
Fix $p_0\in\mathcal A$. For $u\in\mathcal U$ we have
\begin{equation*}
 u\ll T^j,\qquad
 \|a_{p_0}u/p_0^j\|\leqslant\|\beta u\|+\Delta u\ll\Delta T^j .
\end{equation*}
Since $p_0\nmid a_{p_0}$, this restricts $u$ to
$O(1+\Delta T^{2j})$ classes modulo $p_0^j$, each containing
$O_j(1)$ possible values. Hence
$|\mathcal A|^j\ll T^\eps|\mathcal U|\ll T^\eps(1+\Delta T^{2j})$,
which gives \eqref{eq:b-power}.
\end{proof}

\noindent{\it Choice of the parameters.}
For the rest of this section we assume weak Bombieri--Lang over $\mathbb Q$
and use the notation of Proposition \ref{prop:multi}.
For $3\leqslant j\leqslant k-2$ write $r=k-j+1$. Denote the
maximum in \eqref{eq:tk} by $M_j(t)$. On subtracting $t$ from each
of its three entries, the slopes are respectively
\begin{equation*}
 j,\qquad 1+1/j+(j^2-1)/(jr),\qquad j+1+(j-1)/(jr).
\end{equation*}
All three slopes exceed one. Hence, for each $j$, the upper
bound on $t$ in \eqref{eq:tk} is the larger of $(k-1)/(2j+1)$
and the least of the three roots obtained by equating each entry
of $M_j(t)$ to $t-(1+t)/k$. Taking the minimum over $j$ gives $t_k$.

For fixed $3/4<t<1$, the condition $\omega_j>0$ implies $j\gg k$.
Thus for large $k$ we have $\sigma_j<0$ and $\omega_j/j<2t-1$,
so that $(1+t)/k+M_j(t)<t$. Hence $t_k\to1$ and $\tau_k\sim2/k^2$.

To choose the auxiliary parameters we need
$3/4<t_k<1-2/k$. At $t=3/4$ we have $\omega_j<0$ for $j\leqslant6$.
For $j\geqslant7$ we have $\sigma_j=(7-j)/4\leqslant0$ and
$\omega_j/j<1/2$. This proves the lower bound. The third entry
of \eqref{eq:tk} gives, when $\omega_j>0$,
\begin{equation*}
 t\leqslant
 \frac{j-2+k/j-1/k+(j-1)/(jr)}{j+1+1/k+(j-1)/(jr)} .
\end{equation*}
For $j=k-2$ the right side is less than $1-2/k$, since
$4k/3-8+4/k>0$, and $(k-1)/(2j+1)<3/4$.

Take $3/4<t<t_k$ sufficiently close to $t_k$ and put
$J=\lfloor2t/(1-t)\rfloor+1$. Choose $\rho$ satisfying
\begin{align}
 (1+t_k)/k+t_k-t < & \,\, \rho<t-1/2,\notag\\
 \rho+M_j(t) < & \,\, t\qquad(3\leqslant j\leqslant k-2,\ \omega_j\geqslant0).
 \label{eq:b-rho}
\end{align}
Indeed, $(1+t_k)/k<t_k-1/2$. If $\omega_j\geqslant0$ at $t$ then
$\omega_j>0$ at $t_k$, so $t_k-M_j(t_k)\geqslant(1+t_k)/k$.
By the slope bounds above,
\begin{equation*}
 t-M_j(t)>t_k-M_j(t_k)+(t_k-t)
 \geqslant (1+t_k)/k+t_k-t .
\end{equation*}
Thus \eqref{eq:b-rho} holds for some $\rho$ independent of $j$.
Choose $\lambda>0$ sufficiently small and put
\begin{equation}\label{eq:b-eta}
 \eta=(1+\omega_J)/2+\lambda,\qquad \rho+1/2+\lambda<t.
\end{equation}
The lower bound on $\rho$ gives
\begin{equation*}
 B\tau_k=(1+1/k)(1+t_k)<1+t+\rho .
\end{equation*}
Since $(1-t)/2>1/k$ and $\tau_k<1/(k+1)$, we may choose
\begin{equation}\label{eq:b-u}
\tau_k<u<\min\bigg\{t,\frac{1-t}{2},\frac1{k+1},
                       \frac{1+t+\rho}{B}\bigg\}.
\end{equation}
The choice of $J$ and the inequality $t<1-2/k$ give
\begin{equation}\label{eq:b-spacing}
 J\leqslant k-2,\qquad
 2+(J+2)t\leqslant 2+kt<k,\qquad
 0\leqslant \sigma_J<1-t.
\end{equation}
\smallskip
\noindent{\it The choice of primes.}
Put $T=X^t$, $Y=\lfloor X/T\rfloor$, $H=XT^{J+1}$ and let $C$ be
the least common multiple of the binomial coefficients $\binom{k}{j}$
for $1\leqslant j\leqslant k$. Let $1\leqslant R\leqslant X^\rho$ and
suppose that $\alpha_1,\ldots,\alpha_R$ belong to the set of integration
in \eqref{eq:b-moment} and satisfy
\begin{equation}\label{eq:b-sep}
\|C(\alpha_i-\alpha_l)\|>C_1X^{-k}\qquad(i\ne l),
\end{equation}
where $C_1$ is a sufficiently large constant depending only on $k$.
We take representatives in $[0,1)$. For $1\leqslant i\leqslant R$,
remove from $(T,2T]$ all primes dividing the denominator of any reduced
fraction $a/q$ satisfying
\begin{equation}\label{eq:b-cut}
q+X^k|q\alpha_i-a|\leqslant HX^{-\eta}.
\end{equation}
For $Q<q\leqslant2Q$ the fractions lie in an interval of length
$O(HX^{-k-\eta}/Q)$ and are spaced by at least $1/(4Q^2)$. Thus their
total number is
\begin{equation*}
\ll \log X+H^2X^{-k-2\eta}=o(T/\log X)
\end{equation*}
since $H^2X^{-k-2\eta}=X^{t-2\lambda}$ by \eqref{eq:b-eta}.
Each denominator has $O_k(1)$ prime divisors in
$(T,2T]$. We also remove every prime $p\sim T$ for which
\begin{equation}\label{eq:b-remove}
 |C b\alpha_i-a/p^\ell|\leqslant C_2 X^{1-k}/T,\qquad
 p\nmid a,\quad 1\leqslant b\leqslant16X/T,\quad
 3\leqslant\ell\leqslant J+1
\end{equation}
for some integers $a,b,\ell$, where $C_2$ is sufficiently large
in terms of $k$. By \eqref{eq:b-power} the number removed for
each $\ell$ is
\begin{equation*}
 \ll X^\eps\frac XT(1+X^{1-k}T^{2\ell-1})^{1/\ell}
 =o(T/\log X).
\end{equation*}
Indeed, $t>1/2$ and $\ell+1-k-t<0$ since
$J\leqslant k-2$ by $2t/(1-t)<k-2$.
Thus for each $i$ the two exclusions remove $o(T/\log X)$ primes.
By the prime number theorem we can choose sets $\mathcal P_i$ of
the remaining primes with a common cardinality $Z\asymp T/\log X$.

\smallskip
\noindent{\it Multiplicities of the coefficient vectors.}
For $p\in\mathcal P_i$ and $z\in\Z$ with $|z|\leqslant4X$ and $p\nmid z$,
put
\begin{equation*}
\mathbf v(i,p,z)=
 \bigg(\binom{k}{j}\alpha_i p^jz^{k-j}\bigg)_{1\leqslant j\leqslant k}
 \pmod1 .
\end{equation*}
Partition $\T^k$ into half-open boxes $\mathcal Q$ of side lengths $Y^{-j}$
in the respective coordinates. Denote by $m(\mathcal Q)$ the number of
triples $(i,p,z)$ for which $\mathbf v(i,p,z)\in\mathcal Q$.

\begin{lemma}\label{lem:boxes}
Assume weak Bombieri--Lang over $\mathbb Q$. With the parameters
and sets $\mathcal P_i$ chosen above, uniformly for
$1\leqslant R\leqslant X^\rho$ and $\alpha_1,\ldots,\alpha_R$ in the
domain of \eqref{eq:b-moment} satisfying \eqref{eq:b-sep}, we have
\begin{equation}\label{eq:b-occup}
\sum_{\mathcal Q}m(\mathcal Q)^2\ll RXT .
\end{equation}
\end{lemma}

\begin{proof}
The sum in \eqref{eq:b-occup} counts the ordered choices of two
triples $(i,p,z)$ and $(l,p',z')$ whose vectors lie in the same box.
There are integers $n_j$ satisfying
\begin{equation}\label{eq:b-n}
n_j=C(\alpha_i p^jz^{k-j}-\alpha_l p'^jz'^{k-j})+O_k(Y^{-j})
\qquad(1\leqslant j\leqslant k).
\end{equation}
Write $D=pz'-p'z$.

If $D=0$, then $p=p'$ and $z=z'$ by coprimality. The terms with
$i=l$ contribute $O(RXT)$. For $i\ne l$ put $j_1=\lceil J/2\rceil$.
Since $j_1>t/(1-t)$, \eqref{eq:b-n} gives
\begin{equation*}
 zn_{j+1}-pn_j\ll TY^{-j}=o(1)\qquad (j_1\leqslant j<k).
\end{equation*}
Hence $z^{k-j_1}n_k=p^{k-j_1}n_{j_1}$. As $(p,z)=1$,
\begin{equation*}
 p^{k-j_1}\mid n_k,\qquad
 C(\alpha_i-\alpha_l)=\frac{n_k/p^{k-j_1}}{p^{j_1}}+O_k(X^{-k}).
\end{equation*}
Two distinct primes would give fractions differing by $O_k(X^{-k})$.
Since $T^{2j_1}=o(X^k)$, they would coincide and hence be integers,
contrary to \eqref{eq:b-sep}. Thus the contribution with $i\ne l$
is $\ll R^2X\ll RXT$.

\smallskip
\noindent{\it Rational approximations for $D\ne0$.}
For $1\leqslant j<k$ put
\begin{equation*}
L_j=z'n_{j+1}-p'n_j,\qquad L'_j=zn_{j+1}-pn_j .
\end{equation*}
It follows from \eqref{eq:b-n} that
\begin{align*}
L_j  = & \,\, C\alpha_i Dp^jz^{k-j-1}+O_k(TY^{-j}),\\
L'_j = & \,\, C\alpha_l Dp'^jz'^{k-j-1}+O_k(TY^{-j}).
\end{align*}
For $J\leqslant j\leqslant k-2$, we have
$zL_{j+1}-pL_j\ll T^2Y^{-j}=o(1)$ since $t<J/(J+2)$.
The same argument applies to $z'L'_{j+1}-p'L'_j$. Both integers therefore
vanish. In particular $z^{k-1-J}L_{k-1}=p^{k-1-J}L_J$.
Using $(p,z)=(p',z')=1$, we obtain integers $A,A'$ such that
\begin{equation}\label{eq:b-rec}
L_j=A p^{j-J}z^{k-j-1},\qquad
L'_j=A' p'^{j-J}z'^{k-j-1}\qquad(J\leqslant j<k).
\end{equation}
Taking $j=k-1$ gives
\begin{equation}\label{eq:b-rat}
|C\alpha_i Dp^J-A|+|C\alpha_l Dp'^J-A'|\ll HX^{-k}.
\end{equation}
In particular, for given $i,l,p,p'$ and $D$ the two integers are uniquely
determined, since $HX^{-k}=o(1)$.

Write $a_0/q_0=A/(CDp^J)$ in lowest terms with $q_0>0$ and
$g=(A,CDp^J)$. As $|D|\leqslant16XT$, we have
\begin{equation*}
q_0+X^k|q_0\alpha_i-a_0|\ll H/g .
\end{equation*}
If $p\nmid q_0$, then $p^J\mid g$ and $R_X(\alpha_i)\ll XT$,
contrary to \eqref{eq:b-u}. Hence $p\mid q_0$, and by the choice of
$\mathcal P_i$ in \eqref{eq:b-cut} we have
\begin{equation*}
g\ll X^\eta .
\end{equation*}
Since $\eta-(J-2)t=1-k/2+5t/2+\lambda<0$, this gives
$p^{J-2}\nmid A$. The analogous bound holds for $p',A'$.

For given $i,p$ the fraction $A/D$ is unique. Indeed, if $A_1/D_1$
is another such fraction, then \eqref{eq:b-rat} and \eqref{eq:b-spacing} give
\begin{equation*}
AD_1-A_1D\ll XTHX^{-k}=o(1).
\end{equation*}

\smallskip
\noindent{\it Descent in the index.}
For $3\leqslant j\leqslant J$ put
\begin{equation}\label{eq:b-residue}
 E_j=zL_j-pL_{j-1}=z'L'_j-p'L'_{j-1}\ll T^2Y^{1-j}\ll X^{\sigma_j}.
\end{equation}
Both expressions equal
$zz'n_{j+1}-(zp'+z'p)n_j+pp'n_{j-1}$, and the leading terms cancel
by \eqref{eq:b-n}. Starting with $A_J=A$ and $A'_J=A'$, suppose
that at index $j$ we have
\begin{equation*}
 L_j=A_jz^{k-j-1},\qquad L'_j=A'_jz'^{k-j-1},\qquad
 A_j=\frac{A}{p^{J-j}},\quad A'_j=\frac{A'}{p'^{J-j}},
\end{equation*}
with $A_j,A'_j$ integral.
If $\omega_j<0$, then
\begin{equation*}
 g/p^{J-j}\ll X^{\eta-(J-j)t}=X^{(1+\omega_j)/2+\lambda}=o(T),
\end{equation*}
so $p\nmid A_j$, since otherwise $p^{J-j+1}\mid g$.
Similarly $p'\nmid A'_j$. If $\omega_j\geqslant0$,
then $E_j=o(T)$ by \eqref{eq:b-rho}. As
\begin{equation*}
 E_j\equiv A_j z^{k-j}\pmod p,\qquad
 E_j\equiv A'_j z'^{k-j}\pmod {p'},
\end{equation*}
either both coefficients are units at the corresponding primes or
$E_j=0$ and both are divisible by the corresponding primes. In the
latter case
\begin{equation*}
 L_{j-1}=\frac{zL_j}{p}=\frac{A_j}{p}z^{k-j},
 \qquad L'_{j-1}=\frac{z'L'_j}{p'}=\frac{A'_j}{p'}z'^{k-j},
\end{equation*}
so the same identities hold at $j-1$. Since $p^{J-2}\nmid A$,
we stop at an index $j\geqslant3$ with
$p\nmid A_j$ and $p'\nmid A'_j$.

Fix $i,p,l,j$. Write $A_j/D=a/b$ in lowest terms with $b>0$.
Then $a,b$ are fixed and
\begin{equation}\label{eq:b-w}
 A_j=wa,\qquad D=wb,\qquad
 0<|w|\leqslant g/p^{J-j}\ll X^{(1+\omega_j)/2+\lambda},
\end{equation}
since $p^{J-j}w$ divides $A$ and $CDp^J$. Put $m=k-j$.
Now
\begin{equation*}
D n_j=z L_j-z'L'_j=A_j z^m-A'_j z'^m .
\end{equation*}
We have $p\nmid w$ and, if $p'\ne p$, then $p'\nmid D$. Thus
\begin{equation*}
 (w,p')=1,\qquad w\mid Dn_k-p^mA_j=-p'^mA'_j,
\end{equation*}
whence $w\mid A'_j$. Writing $A'_j=wa'$ gives
\begin{equation}\label{eq:b-identity}
b n_j=a z^m-a'z'^m .
\end{equation}
By \eqref{eq:b-rat},
\begin{equation}\label{eq:b-fraction}
\bigg|C b\alpha_i-\frac{a}{p^{j}}\bigg|
 +\bigg|C b\alpha_l-\frac{a'}{p'^{j}}\bigg|
 \ll \frac{X^{1-k}T}{|w|}.
\end{equation}
Since $b$ depends only on $i,p,j$, the prime $p'$ determines
$a'$ for fixed $i,p,l,j$. Indeed,
\begin{equation*}
 C b\alpha_l p'^j-a'\ll X^{1-k}T^{j+1}/|w|
 \leqslant HX^{-k}=o(1).
\end{equation*}
We also have
\begin{equation}\label{eq:b-wshort}
 |w|\leqslant T^2\quad(p\ne p'),\qquad
 |w|\leqslant T\quad(p=p').
\end{equation}
Indeed, if $|w|>T^2$ then $b\leqslant16XT/|w|\leqslant16X/T$,
contradicting \eqref{eq:b-remove} with $\ell=j$. If $p=p'$,
then $p\mid b$ as $p\nmid w$. For $|w|>T$, divide the first
approximation in \eqref{eq:b-fraction} by $p$. This contradicts
\eqref{eq:b-remove} with $b/p$ and $\ell=j+1$.

\smallskip
\noindent{\it Counting $z,z'$ for fixed $p',w$.}
For fixed $p'$ put $v=z/w\bmod p$. We show that $v$ belongs to
a fixed set of $O_k(1)$ nonzero residues.
If $p\ne p'$, then $D=pz'-p'z=wb$ gives $v\equiv-b/p'\pmod p$.
If $p=p'$, write $b=p b_0$ and $z'=z+wb_0$. If $p\nmid b_0$, then
\eqref{eq:b-identity} gives
\begin{equation*}
a v^m-a'(v+b_0)^m\equiv0\pmod p ,
\end{equation*}
whose constant term is nonzero. If $p^\nu\parallel b_0$ with
$\nu\geqslant1$, then $p^\nu\mid a-a'$ by the same identity,
since $p\nmid z$. Dividing \eqref{eq:b-identity} by $p^\nu$ and
reducing modulo $p$ gives
\begin{equation*}
\frac{a-a'}{p^\nu}v^m-m a'\frac{b_0}{p^\nu}v^{m-1}\equiv0\pmod p .
\end{equation*}
The coefficient of $v^{m-1}$ is nonzero for $p>k$. Consequently
for given $p',w$ there are $O_k(X/T)$ choices for $z$ and each
determines $z'$.

\smallskip
\noindent{\it Counting $p'$ and $w$.}
Restrict $w$ to $W\leqslant|w|<2W$.
By \eqref{eq:b-power} and the second approximation in
\eqref{eq:b-fraction}, the number of choices for $p'$ is
\begin{equation}\label{eq:b-primecount}
 \ll X^\eps\big(1+X^{\omega_j}/W\big)^{1/j}.
\end{equation}
If $\omega_j<0$, this is $O(X^\eps)$ and \eqref{eq:b-w} gives
$O(X^{1/2+\lambda})$ choices for $w$. Suppose $\omega_j\geqslant0$.
Then $0\leqslant\sigma_J\leqslant\sigma_j$ by \eqref{eq:b-spacing}.
For fixed $p'$ and $E=E_j$ the congruence
\begin{equation*}
 E\equiv a v^m w^{m+1}\pmod p
\end{equation*}
gives $O_k(1)$ classes for $w$ modulo $p$. If $p'\ne p$ we also have
\begin{equation*}
 E\equiv a'(b/p)^m w^{m+1}\pmod {p'},
\end{equation*}
since $pz'\equiv wb\pmod {p'}$ and $p'\nmid b$. Hence the
Chinese remainder theorem and \eqref{eq:b-wshort} give $O_k(1)$
choices for $w$ in either case. Write $\mathcal W$ for the set of possible $w$ for fixed $p'$
in the given range. Then
\begin{equation}\label{eq:b-W}
 |\mathcal W|\ll\min(W,X^{\sigma_j}).
\end{equation}

For $p'=p$, \eqref{eq:b-W} gives $O(X^{\sigma_j})$ choices for
$(p',w)$. Suppose now that $p'\ne p$. By the
Chinese remainder theorem there is an integer $c$ coprime to $pp'$,
independent of $w$, such that
\begin{equation*}
 E\equiv c w^r\pmod {pp'},\qquad r=m+1=k-j+1\geqslant3.
\end{equation*}
Indeed, since $a'$ is fixed by $p'$, the congruences
\begin{equation*}
 c\equiv a(-b/p')^m\pmod p,\qquad c\equiv a'(b/p)^m\pmod {p'}
\end{equation*}
determine $c$ modulo $pp'$ independently of $w$.
Restrict $\mathcal W$ to one sign at a time. Let $\mathcal U$ be
the set of sums $u=w_1^r+\cdots+w_r^r$ with $w_i\in\mathcal W$.
By \eqref{eq:b-residue},
\begin{equation*}
 |u|\ll W^r,\qquad
 cu\equiv\sum_{\nu=1}^r E_j(w_\nu)\pmod{pp'},\qquad
 |E_j(w_\nu)|\ll X^{\sigma_j},
\end{equation*}
where $E_j(w_\nu)$ is any value of $E_j$ corresponding to $w_\nu$.
Since $(c,pp')=1$, we have $|\mathcal U|\ll X^{\sigma_j}(1+W^r/T^2)$.
Cauchy's inequality and \eqref{eq:dw} in degree $r$ give
\begin{align*}
 |\mathcal W|^{2r}
 \leqslant & \,\, |\mathcal U|
 \int_\T\bigg|\sum_{w\in\mathcal W}e(\alpha w^r)\bigg|^{2r}\dd\alpha\\
 \ll & \,\, X^{\sigma_j+\eps}(1+W^r/T^2)|\mathcal W|^r .
\end{align*}
Hence $|\mathcal W|^r\ll X^{\sigma_j+\eps}(1+W^r/T^2)$ for the
full set as well.
Combining this with \eqref{eq:b-W} gives
\begin{equation*}
 |\mathcal W|\ll X^\eps\big\{
 \min(W,X^{\sigma_j/r})
 +\min(X^{\sigma_j},W X^{(\sigma_j-2t)/r})\big\}.
\end{equation*}
Multiplying by \eqref{eq:b-primecount} and including the contribution
from $p'=p$, we obtain
\begin{align*}
 \#\{(p',w)\}
  \ll & \,\, X^\eps\big\{ X^{\sigma_j}
 +X^{\omega_j/j+(j-1)\sigma_j/(jr)}
 +X^{\sigma_j+(\omega_j-\sigma_j)/j-(2t-\sigma_j)/(jr)}\big\}\\
  \ll & \,\, X^{M_j(t)+\eps}.
\end{align*}
For the last two terms we used
$W^{-1/j}\min(U,VW)\leqslant U^{1-1/j}V^{1/j}$.
Summing over $i,p,l,j$ and the dyadic ranges of $w$, the total
contribution with $D\ne0$ is
\begin{equation*}
 \ll R^2 T\frac XT X^\eps
 \bigg(X^{1/2+\lambda}+
       \sum_{\substack{3\leqslant j\leqslant J\\\omega_j\geqslant0}}
           X^{M_j(t)}\bigg)\ll RXT
\end{equation*}
by \eqref{eq:b-rho} and \eqref{eq:b-eta}. Together with the contribution
from $D=0$, this proves \eqref{eq:b-occup}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:multi}]
For $R$ points as in Lemma \ref{lem:boxes}, we first estimate
$\sum_{i=1}^R|f_X(\alpha_i)|$. Put
\begin{equation*}
G(\vec\xi)=\sum_{1\leqslant h\leqslant Y}
 e\bigg(\sum_{j=1}^k\xi_j h^j\bigg).
\end{equation*}
By the mean value theorem of Bourgain, Demeter and Guth
\cite[Theorem 1.1]{BDG},
\begin{equation*}
\int_{\T^k}|G(\vec\xi)|^B\,\dd\vec\xi\ll Y^{B/2+\eps}.
\end{equation*}
For $\mathbf w\in\T^k$, write
$M_{\mathcal Q}=\sup_{\vec\xi\in\mathcal Q}
 |G(\vec\xi+\mathbf w)|$. As in \cite[(13.11)]{DWweyl}, uniformly
in $\mathbf w$,
\begin{equation}\label{eq:b-vmvt}
\sum_{\mathcal Q} M_{\mathcal Q}^{B}\ll Y^{B+\eps}.
\end{equation}
Indeed, $|G|^B$ has degree at most $BY^j/2$ in $\xi_j$.
Applying the convolution argument of \eqref{eq:a-grid} in all $k$
coordinates, we obtain
\begin{equation*}
 \sum_{\mathcal Q}M_{\mathcal Q}^B
 \ll Y^{1+\cdots+k}\int_{\T^k}|G(\vec\xi+\mathbf w)|^B\dd\vec\xi
 \ll Y^{B+\eps}.
\end{equation*}
By H\"older's inequality and Lemma \ref{lem:boxes},
\begin{align*}
\sum_{i=1}^{R}\sum_{p\in\mathcal P_i}
 \sum_{\substack{|z|\leqslant4X\\p\nmid z}}
 |G(\mathbf v(i,p,z)+\mathbf w)|
  \leqslant & \,\, \sum_{\mathcal Q}m(\mathcal Q)M_{\mathcal Q}\\
  \ll & \,\, X^\eps(RXT)^{1-1/B}Y,
\end{align*}
since $m(\mathcal Q)^{B/(B-1)}\leqslant m(\mathcal Q)^2$.

Writing $n=z+ph$, we obtain
\begin{equation*}
XYZ f_X(\alpha_i)=
\sum_{p\in\mathcal P_i}\sum_{|z|\leqslant4X}
\sum_{\substack{1\leqslant h\leqslant Y\\ X<z+ph\leqslant2X}}
 e\big(\alpha_i(z+ph)^k\big).
\end{equation*}
The terms with $p\mid z$ contribute $O(XYZ/T)$ for each $i$.
For the remaining terms the sum over $h$ is bounded in modulus by
\begin{equation*}
\int_{\T}\min\{Y,(2\|\theta\|)^{-1}\}
 |G(\mathbf v(i,p,z)+\theta\mathbf e_1)|\,\dd\theta ,
\end{equation*}
where $\mathbf e_1=(1,0,\ldots,0)$. Since the integral of the kernel is
$O(\log(2Y))$, we deduce that
\begin{equation*}
\sum_{i=1}^{R}|f_X(\alpha_i)|
 \ll R/T+X^\eps R^{1-1/B}(XT)^{-1/B}.
\end{equation*}

We now restrict the points in \eqref{eq:b-sep} to a level set
$V<|f_X(\alpha)|\leqslant2V$ in \eqref{eq:b-moment}, where
$V\geqslant X^{-u}$. Since $T^{-1}=o(V)$, we obtain
\begin{equation*}
 R\ll X^{-1-t+\eps}V^{-B}
 \leqslant X^{Bu-1-t+\eps}=o(X^\rho)
\end{equation*}
by \eqref{eq:b-u}, on taking $\eps$ sufficiently small. In particular,
no $\lfloor X^\rho\rfloor$ points of this level set satisfy
\eqref{eq:b-sep}. We may therefore apply the bound for $R$ to a
maximal subset satisfying \eqref{eq:b-sep}. The translates of
$\{\beta\in\T:\|C\beta\|\leqslant C_1X^{-k}\}$ about these points
cover the level set. Its contribution to \eqref{eq:b-moment} is
\begin{equation*}
 \ll RX^{-k}V^B\ll X^{-k-1-t+\eps}.
\end{equation*}
Summing over dyadic $V$ and adjusting $\eps$ proves \eqref{eq:b-moment}.
\end{proof}

\section{Large values on a dyadic interval}\label{sec:kernel}

Let $M\geqslant2$ and put
\begin{equation*}
T(\alpha)=M^{-1}\sum_{p\sim M}a_pe(\alpha p^k),\qquad
 |a_p|\ll M^d\mathds{1}_{\PP_\gamma}(p),\qquad d=1-\gamma.
\end{equation*}
For $a\geqslant0$ let $\mu_a$ be the measure of
$\{\alpha\in\T:|T(\alpha)|>M^{-a}\}$. We write
\begin{equation*}
\sigma_k=\begin{cases}
 2^{-k},&3\leqslant k\leqslant7,\\
 1/(3k(k-1)),&k\geqslant8.
 \end{cases}
\end{equation*}
For $k\geqslant11$ take $B=k(k+1)$ and fix $t,u$ as in
Proposition \ref{prop:multi}. For $3\leqslant k\leqslant10$ put
$u=\tau_k$ and omit all terms involving $B$ or $t$ below.

\begin{proposition}\label{prop:levels}
Assume weak Bombieri--Lang over $\mathbb Q$. For each fixed $\xi>0$
we have
\begin{align}
\mu_a \ll & \,\, M^{-k+\eps}
 \big(M^{4a+2d}+M^{2Ba+Bd-1-t}\big)
 &&(2a+d\leqslant\tau_k-\xi),\label{eq:medium}\\
\mu_a \ll & \,\, M^{-k+4a+\eps}
 &&(4a+d\leqslant\sigma_k-\xi),\label{eq:extreme}\\
\mu_a \ll & \,\, M^{-k+2ka+\eps}
 &&(2a+d\leqslant\sigma_k-\xi).\label{eq:single}
\end{align}
\end{proposition}

\begin{proof}
We first estimate Guo's kernel
\begin{equation*}
\Phi_M(v)=M^{-2}\sum_{\substack{x,y\sim M\\(x,y)=1}}e(v(x^k+y^k)).
\end{equation*}
By M\"obius inversion,
\begin{equation}\label{eq:mob}
\Phi_M(v)=\sum_{l\leqslant M^{2u}}\frac{\mu(l)}{l^2}
 f_{M/l}(l^kv)^2+O(M^{-2u}).
\end{equation}
The error is $\ll\sum_{l>M^{2u}}l^{-2}$. In the term indexed by $l$
put $X=M/l$ and $w=l^kv$. For $k\geqslant11$ let $\mathcal B_X$
denote the set of integration in \eqref{eq:b-moment}, and for
$k\leqslant10$ put $\mathcal B_X=\varnothing$. The terms with
$w\in\mathcal B_X$ contribute at most
\begin{equation*}
H_M(v)=\sum_{l\leqslant M^{2u}}l^{-2}|f_{M/l}(l^kv)|^2
 \mathds{1}_{\mathcal B_{M/l}}(l^kv).
\end{equation*}
We estimate the remaining terms as in \cite[Lemma~3]{Guo}.

For $R_X(w)\leqslant 2X^{ku}$ write
$w=b/r+y/X^k$ with $(b,r)=1$, $r(1+|y|)=R_X(w)$. Summing in
residue classes gives
\begin{align*}
 f_X(w) = & \,\, A(r,b)W(y)+O(r(1+|y|)/X),\\
 A(r,b) = & \,\, r^{-1}\sum_{x\bmod r}e(bx^k/r),\qquad
 W(y)=\int_1^2e(yz^k)\dd z .
\end{align*}
We have $A(r,b)\ll r^{-1/k+\eps}$ and $W(y)\ll(1+|y|)^{-1}$
as in \cite[Lemma~3]{Guo}. Hence the error after squaring is
\begin{equation*}
\ll X^{-1+\eps}(X^{ku})^{1-1/k}+X^{-2+2ku}
\ll X^{-2u+\eps},
\end{equation*}
since $(k+1)u\leqslant1$.

If $R_X(w)>2X^{ku}$, then $f_X(w)\ll X^{-u+\eps}$ outside
$\mathcal B_X$.
For $k=3,4$ this follows from the proof of \cite[Lemma~3]{Guo}.
For $k=5$ use \cite[Theorem~1.3 and (10.3)]{DWweyl}, and for
$6\leqslant k\leqslant10$ use Proposition \ref{prop:centre}, taking
the difference of the sums up to $2X$ and $X$. For $k\geqslant11$
and $R_X(w)<X^{2-2u}$ we use \cite[(10.2)]{DWweyl} with the
minimizing fraction to obtain
\begin{equation*}
 f_X(w)\ll R_X(w)^{-1/k}+X^{-1+\eps}R_X(w)^{1/2}.
\end{equation*}
When $R_X(w)\geqslant X^{2-2u}$ the assertion follows from the
definition of $\mathcal B_X$.

It remains to sum the main terms for $R_X(w)\leqslant2X^{ku}$.
For each such $l$, reduce $v-y/M^k$ modulo one to $a/q$. Since
$l^k(v-y/M^k)\equiv b/r\pmod1$, we have
\begin{equation*}
 v=a/q+y/M^k\pmod1,\qquad r=q/(q,l^k),\qquad A(r,b)=A(q,al^k).
\end{equation*}
Put $Q=M^{k/2}/4$. If $q(1+|y|)>Q$, then
\begin{equation*}
 l^{-2}A(r,b)^2W(y)^2
 \ll M^\eps l^{-2}\{r(1+|y|)\}^{-2/k}
 \ll M^{-1+\eps},
\end{equation*}
since $q\leqslant rl^k$. The sum over $l$ is $O(M^{-2u+\eps})$
by $4u\leqslant1$. For $q(1+|y|)\leqslant Q$ the reduced fraction $a/q$ is
independent of $l$. Indeed, two such fractions would satisfy
\begin{equation*}
 q_1q_2\|a_1/q_1-a_2/q_2\|\leqslant 2Q^2/M^k<1
\end{equation*}
and hence coincide modulo one. If no such fraction exists, the main
terms contribute $O(M^{-2u+\eps})$ in total. Otherwise, for each $l$
reduce $al^k/q$ to $b/r$. Then $w=b/r+y/X^k$ modulo one.
If $r(1+|y|)\leqslant2X^{ku}$, the same spacing argument gives
uniqueness since $8X^{2ku-k}<1$ for large $X$. Also
$2X^{ku}<X^{2-2u}$, so $w\notin\mathcal B_X$. For the remaining
$l$ we insert the missing main terms at a total cost
\begin{equation*}
 \ll\sum_{l\leqslant M^{2u}}l^{-2}(M/l)^{-2u+\eps}
 \ll M^{-2u+\eps}.
\end{equation*}
We now sum over $l$ with the coefficients $\mu(l)/l^2$.
Extending the sum to infinity costs $O(M^{-2u})$, and
\cite[(13)]{Guo} gives
\begin{equation*}
 \sum_{l=1}^\infty\frac{\mu(l)}{l^2} A(q,al^k)^2\ll q^{-1+\eps}.
\end{equation*}
Consequently \eqref{eq:mob} gives
\begin{align*}
\Phi_M(v) \ll & \,\, M^{-2u+\eps}+M^\eps G_M(v)+H_M(v),\\
G_M(v) = & \,\, \sum_{q\leqslant Q}\frac1q\sum_{a\bmod q}\sum_{j\in\Z}
 \frac1{1+M^{2k}(v-a/q+j)^2}.
\end{align*}
Direct integration gives
\begin{equation*}
\widehat G_M(0)\ll M^{-k/2},\qquad
\widehat G_M(n)=\pi M^{-k}e^{-2\pi|n|/M^k}
 \sum_{\substack{q\leqslant Q\\q\mid n}}1\ll M^{-k+\eps}\quad(n\ne0).
\end{equation*}
For $k\geqslant11$, Minkowski's inequality and \eqref{eq:b-moment}
give
\begin{equation*}
\|H_M\|_{B/2}\ll
\sum_{l\leqslant M^{2u}}l^{-2}(M/l)^{-2(k+1+t)/B+\eps}
\ll M^{-2(k+1+t)/B+\eps},
\end{equation*}
since multiplication by $l^k$ preserves measure on $\T$ and
$2(k+1+t)/B<1$. For a measurable set $E$ of measure $\mu$,
Parseval's identity gives
\begin{equation*}
 \int_{E^2}G_M(\alpha-\beta)\dd\alpha\dd\beta
 \ll M^{-k/2}\mu^2+M^{-k+\eps}\mu .
\end{equation*}
For $k\geqslant11$, H\"older's inequality gives
\begin{align*}
 \int_{E^2}H_M(\alpha-\beta)\dd\alpha\dd\beta
 \leqslant & \,\, \mu^{1-2/B}\int_E\|H_M(\cdot-\beta)\|_{B/2}\dd\beta\\
 \ll & \,\, M^{-2(k+1+t)/B+\eps}\mu^{2-2/B}.
\end{align*}
Since $k/2\geqslant2u$, we deduce that
\begin{align}
\int_{E^2}|\Phi_M(\alpha-\beta)|\dd\alpha\dd\beta
 \ll & \,\, M^{-2u+\eps}\mu^2+M^{-k+\eps}\mu\notag\\
& \,\,\quad +M^{-2(k+1+t)/B+\eps}\mu^{2-2/B}.
\label{eq:kernel-int}
\end{align}

Take $E=\{|T|>M^{-a}\}$ and $\mu=\mu_a$. Since
$\sum_p|a_p|^2\ll M^{1+d}$, the equal primes in $T^2$ contribute
$O(M^{-1+d})$, which is $o(M^{-2a})$ in \eqref{eq:medium}.
Choose $g$ of modulus one on $E$ with $gT^2=|T|^2$, and put
\begin{equation*}
 Z(x,y)=\int_E g(\alpha)e(\alpha(x^k+y^k))\dd\alpha .
\end{equation*}
For nonnegative weights $\nu$ positive on the support of $a_p$,
Cauchy's inequality gives
\begin{equation}\label{eq:cs-kernel}
 M^{4-4a}\mu^2\ll
 \bigg(\sum_{\substack{p\sim M\\a_p\ne0}}\frac{|a_p|^2}{\nu(p)}\bigg)^2
 \sum_{\substack{x,y\sim M\\(x,y)=1}}\nu(x)\nu(y)|Z(x,y)|^2 .
\end{equation}
Indeed distinct primes are coprime. With $\nu=1$ the last sum
is at most $M^2$ times the integral in \eqref{eq:kernel-int}.
It follows that
\begin{equation*}
 M^{-4a-2d}\mu^2\ll
 M^{-2u+\eps}\mu^2+M^{-k+\eps}\mu+
 M^{-2(k+1+t)/B+\eps}\mu^{2-2/B}.
\end{equation*}
Since $4a+2d\leqslant2\tau_k-2\xi\leqslant2u-2\xi$, we may absorb
the first term on the right. The second term gives
$\mu\ll M^{-k+4a+2d+\eps}$ if it dominates. Otherwise
$\mu^{2/B}\ll M^{4a+2d-2(k+1+t)/B+\eps}$ for $k\geqslant11$.
This proves \eqref{eq:medium} on adjusting $\eps$.

We next prove \eqref{eq:extreme} and \eqref{eq:single}. If $d=0$,
these follow from \eqref{eq:medium} and \eqref{eq:dw}, since
$B\sigma_k/2<1+t$ for $k\geqslant11$. Let $0<d<\sigma_k$ and take $M$ sufficiently large in terms of $d$,
the bounded range being trivial. Put
\begin{equation*}
 H=\lfloor M^d/4\rfloor,\qquad \nu(x)=C\mathcal F_H(x^\gamma).
\end{equation*}
For $p\sim M$ in $\PP_\gamma$,
\begin{equation*}
 H\|p^\gamma\|\leqslant H\big((p+1)^\gamma-p^\gamma\big)
 \leqslant HM^{-d}\leqslant1/4.
\end{equation*}
Thus $\mathcal F_H(p^\gamma)\gg H\gg M^d$, and $\nu(p)\geqslant|a_p|$
for a sufficiently large constant $C$.
We claim that, uniformly for $\alpha,\beta\in\R$,
\begin{equation}\label{eq:weight}
 M^{-1}\sum_{x\sim M}(\nu(x)-C)e(\alpha x^k+\beta x)
 \ll M^{d-\sigma_k+\eps}.
\end{equation}
For $k\leqslant7$, expand $\mathcal F_H$ and use \eqref{eq:u-diff}
with $R=\lfloor M\rfloor$ and $G=hM^\gamma$, $1\leqslant h<H$.
Since $G\leqslant M$, the sum over the positive frequencies is
$\ll\sum_{h<H}(hM^\gamma)^{-1/2^k}\ll M^{d-1/2^k}$.
For $k\geqslant8$ we apply \eqref{eq:u-pert} with $X=L=M$ and
$\rho=1/3$. Negative frequencies satisfy the same bounds.

In particular $\sum_{x\sim M}\nu(x)\ll M$. Let
\begin{equation*}
 A_l(v)=M^{-1}\sum_{\substack{x\sim M\\l\mid x}}\nu(x)e(vx^k)
\end{equation*}
and let $A_l^0(v)$ denote the corresponding sum with weight $C$.
Expanding the divisibility condition in additive characters and using
\eqref{eq:weight} gives
\begin{equation*}
 \sup_l|A_l(v)-A_l^0(v)|\ll M^{d-\sigma_k+\eps},
 \qquad \sum_l(|A_l(v)|+|A_l^0(v)|)\ll M^\eps ,
\end{equation*}
the second assertion following from the divisor bound. Therefore
\begin{align*}
M^{-2}\sum_{\substack{x,y\sim M\\(x,y)=1}}
 \nu(x)\nu(y)e(v(x^k+y^k))-C^2\Phi_M(v)
  = & \,\, \sum_l\mu(l)\big(A_l(v)^2-A_l^0(v)^2\big)\\
  \ll & \,\, M^{d-\sigma_k+\eps}.
\end{align*}
Since $\sum_{\substack{p\sim M\\a_p\ne0}}|a_p|^2/\nu(p)\ll M$, \eqref{eq:cs-kernel}
now gives, by \eqref{eq:kernel-int},
\begin{equation*}
 M^{-4a}\mu^2\ll M^{d-\sigma_k+\eps}\mu^2+
 M^{-2u+\eps}\mu^2+M^{-k+\eps}\mu+
 M^{-2(k+1+t)/B+\eps}\mu^{2-2/B}.
\end{equation*}
On the range in \eqref{eq:extreme} the first two terms can be
absorbed, and $2Ba<1+t$ for $k\geqslant11$. This proves
\eqref{eq:extreme}.

Finally choose $g$ on $E$ so that $gT=|T|$ and $|g|=1$. One application
of the weighted Cauchy inequality followed by \eqref{eq:weight} gives
\begin{equation*}
M^{-2a}\mu^2\ll M^{-1}\sum_{x\sim M}
 \bigg|\int_Eg(\alpha)e(\alpha x^k)\dd\alpha\bigg|^2
 +M^{d-\sigma_k+\eps}\mu^2 .
\end{equation*}
The sum is $\ll M^\eps\mu^{2-1/k}$ by duality in \eqref{eq:dw}.
Absorbing the error gives \eqref{eq:single}, as required.
\end{proof}

\section{A mixed mean value}\label{sec:mixed}

For $1\leqslant i\leqslant s$ put
\begin{equation*}
H_i(\alpha)=P^{-b_i}F_{\gamma_i,b_i}(\alpha;P)
=\sum_{n\in T_i}w_i(n)e(\alpha n^k),\qquad
T_i=\PP_{\gamma_i}\cap[1,P].
\end{equation*}
For either choice of $b_i$ we have
$|T_i|\ll P^{\gamma_i}$ and $w_i(n)\ll P^{-\gamma_i}$.
In particular $\sum_{n\in T_i}|w_i(n)|\ll1$.

\begin{proposition}\label{prop:mix}
Assume weak Bombieri--Lang over $\mathbb Q$.
Let $i<j$, so that $d_i\leqslant d_j$, and let $r$ be an integer with
$2\leqslant r\leqslant\lfloor(k+2)/2\rfloor$. Write
$L=2k+2-2r$ and let $\Delta_{ij}$ be as in \eqref{eq:cost} with $r_j=r$.
Then
\begin{equation}\label{eq:mixed-moment}
\int_\T |H_i(\alpha)|^{2k+2-2r}|H_j(\alpha)|^{2r}\dd\alpha
\ll P^{-k+Ld_i/2+\Delta_{ij}+\eps}.
\end{equation}
\end{proposition}

In the expansion of $|H_i|^{2k+2-2r}$ we apply the estimate of
Davidson and Wooley to $k$ coordinates whenever possible. For the
remaining tuples we estimate the second moment of the number of
representations of a given integer as a signed sum of powers.

For every choice of signs $\delta_1,\ldots,\delta_k$, apply
\cite[Lemma 4.1]{DWblock} with auxiliary degree greater than $2/\eps$.
Taking the product of the resulting nonzero polynomials over the sign
patterns gives a nonzero polynomial $Q_k$ such that
\begin{equation}\label{eq:exc-fibre}
\#\bigg\{\mathbf x\in[1,P]^k\cap\Z^k:
 \sum_{\nu=1}^k\delta_\nu x_\nu^k=a,\ Q_k(\mathbf x)\ne0\bigg\}
 \ll P^\eps
\end{equation}
uniformly in $a\in\Z$ and in the signs. For $0\leqslant h<k$ choose
$Q_h$ to be a nonzero coefficient of $Q_k$ regarded as a polynomial in
its last $k-h$ variables. Thus $Q_0$ is a nonzero constant, and
$Q_h(\mathbf u)\ne0$ implies that $Q_k(\mathbf u,\mathbf v)$ is a
nonzero polynomial in $\mathbf v$.

For a nonempty $T\subset[1,P]\cap\Z$ and $L\geqslant k$ put
\begin{equation*}
\mathcal E_L(T)=
 \{\mathbf x\in T^L:Q_k(\mathbf x_I)=0
     \text{ for every } I\subset\{1,\ldots,L\},\ |I|=k\},
\end{equation*}
where the entries of $\mathbf x_I$ are taken in increasing order of
their indices. The grid bound \cite[(11)]{Guo} gives
\begin{equation}\label{eq:exc-size}
|\mathcal E_L(T)|\ll |T|^{k-1}.
\end{equation}
We use the same bound below for polynomials with coefficients depending
on fixed coordinates. Its constant depends only on the number of
variables and the degrees.

\begin{lemma}\label{lem:exc-square}
Let $L\geqslant k$, fix signs $\delta_\nu\in\{-1,1\}$ and write
$\Phi(\mathbf x)=\sum_{\nu=1}^{L}\delta_\nu x_\nu^k$. Under weak
Bombieri--Lang over $\mathbb Q$ one has
\begin{equation}\label{eq:exc-square}
\int_\T\bigg|\sum_{\mathbf x\in\mathcal E_L(T)}
 e(\alpha\Phi(\mathbf x))\bigg|^2\dd\alpha
 \ll_{k,L,\eps}P^\eps |T|^L .
\end{equation}
\end{lemma}

\begin{proof}
For $\mathbf x\in\mathcal E_L(T)$ let
\begin{equation*}
 h=\max\{|I|:|I|\leqslant k,\ Q_{|I|}(\mathbf x_I)\ne0\}.
\end{equation*}
Since $Q_0\ne0$, we have $0\leqslant h<k$. Denote the corresponding
class by $\mathcal E_h^*$. For every $\mathbf x\in\mathcal E_h^*$,
$Q_{h+1}(\mathbf x_I)=0$ whenever $|I|=h+1$. Hence by
\cite[(11)]{Guo},
\begin{equation*}
 \#\{\mathbf x_J:\mathbf x\in\mathcal E_h^*\}
 \ll |T|^{\min(h,|J|)}
 \qquad(J\subset\{1,\ldots,L\}).
\end{equation*}
By Cauchy's inequality and orthogonality it suffices to bound
\begin{equation*}
 \#\{(\mathbf x,\mathbf y)\in(\mathcal E_h^*)^2:
          \Phi(\mathbf x)=\Phi(\mathbf y)\}
 \ll P^\eps|T|^L .
\end{equation*}
Fix $I$ with $|I|=h$ and $Q_h(\mathbf x_I)\ne0$. Suppose first that
some $(k-h)$-element set $J$ satisfies
$Q_k(\mathbf x_I,\mathbf y_J)\ne0$. Fixing the coordinates outside
$I$ in $\mathbf x$ and outside $J$ in $\mathbf y$ costs at most
\begin{equation*}
 O\big(|T|^{L-h}|T|^h\big)=O(|T|^L)
\end{equation*}
by the projection bound for $\mathbf y$. The equation then determines
the signed sum of the $k$ remaining powers, so that
\eqref{eq:exc-fibre} gives $O(P^\eps)$ choices for these coordinates.

Otherwise fix $\mathbf x$, in $O(|T|^h)$ ways. The polynomial
$Q_k(\mathbf x_I,\mathbf v)$ is nonzero and vanishes at $\mathbf y_J$
for every $J$ of size $k-h$. A further application of
\cite[(11)]{Guo} gives $O(|T|^{k-h-1})$ choices for $\mathbf y$.
This contributes $O(|T|^{k-1})$ solutions. Summing over the boundedly
many choices of $h,I,J$ proves \eqref{eq:exc-square}.
\end{proof}

\begin{proof}[Proof of Proposition \ref{prop:mix}]
For $\ell\in\{i,j\}$ and even $L\geqslant k$, expand
$|H_\ell|^L$ with $L/2$ positive and $L/2$ negative signs. Denote the
part from $\mathcal E_L(T_\ell)$ by $E_{\ell,L}$ and the rest by
$G_{\ell,L}$. With $\|\cdot\|_p$ denoting the norm on $\T$, we have
\begin{align}
\sup_{n\in\Z}|\widehat G_{\ell,L}(n)|
  \ll & \,\, P^{-k\gamma_\ell+\eps},\label{eq:exc-good}\\
\sum_{n\in\Z}|\widehat E_{\ell,L}(n)|
  \ll & \,\, P^{-(L-k+1)\gamma_\ell},\qquad
\|E_{\ell,L}\|_2\ll P^{-L\gamma_\ell/2+\eps}.
\label{eq:exc-bad}
\end{align}
Indeed, for \eqref{eq:exc-good} choose $k$ coordinates at which $Q_k$
does not vanish. Sum the weights of the other coordinates trivially
and use \eqref{eq:exc-fibre} for the chosen ones. The first bound
in \eqref{eq:exc-bad} follows from \eqref{eq:exc-size}. For the second,
expand the square and bound the weights for the two tuples by
$O(P^{-2L\gamma_\ell})$ before applying Lemma \ref{lem:exc-square}.

Put $L=2k+2-2r\geqslant k$. The contribution of $G_{i,L}$ to
\eqref{eq:mixed-moment} is $O(P^{-k\gamma_i+\eps})$ by
\eqref{eq:exc-good}, since the sum of the absolute values of the
Fourier coefficients of $|H_j|^{2r}$ is $O(1)$.
If $2r<k$, then by \eqref{eq:dw} and H\"older's inequality
\begin{equation*}
\big\||H_j|^{2r}\big\|_2\ll P^{-r\gamma_j+\eps}.
\end{equation*}
If $2r\geqslant k$, write $|H_j|^{2r}=G_{j,2r}+E_{j,2r}$. For the
product $E_{i,L}E_{j,2r}$ we use Cauchy's inequality, and for
$E_{i,L}G_{j,2r}$ we use
\begin{equation*}
 \int_\T E_{i,L}G_{j,2r}\dd\alpha
 \ll\sup_{m\in\Z}|\widehat G_{j,2r}(m)|
 \sum_{n\in\Z}|\widehat E_{i,L}(n)|
 \ll P^{-(k+3-2r)\gamma_i-k\gamma_j+\eps}
\end{equation*}
by \eqref{eq:exc-good} and \eqref{eq:exc-bad}. In both ranges we obtain
\begin{equation*}
\int_\T E_{i,L}|H_j|^{2r}\dd\alpha
 \ll P^{-(k+1-r)\gamma_i-r\gamma_j+\eps}
  +\mathds{1}_{2r\geqslant k}
    P^{-(k+3-2r)\gamma_i-k\gamma_j+\eps}.
\end{equation*}
Since
\begin{align*}
 k d_i-Ld_i/2 = & \,\, (r-1)d_i,\\
 k-(k+1-r)\gamma_i-r\gamma_j-Ld_i/2 = & \,\, rd_j-1,\\
 k-(k+3-2r)\gamma_i-k\gamma_j-Ld_i/2
  = & \,\, kd_j-(k+3-2r)-(r-2)d_i ,
\end{align*}
the three bounds give \eqref{eq:mixed-moment}.
\end{proof}

\section{The major arcs}\label{sec:major}

\begin{proposition}\label{prop:major}
Let $\gamma_0<\gamma_i\leqslant1$ and $b_i\in\{1,\gamma_i\}$
for $1\leqslant i\leqslant s$. If $c>0$ is sufficiently small, then
\begin{align}
&\int_{\mathfrak M}\prod_{i=1}^s F_{\gamma_i,b_i}(\alpha;P)
  e(-N\alpha)\dd\alpha\notag\\
&\qquad=\mathfrak S_{k,s}(N)\frac{\prod_{i=1}^s b_i\Gamma(b_i/k)}{\Gamma(B_0/k)}
 \frac{P^{B_0-k}}{(\log N)^s}
 +O\bigg(\frac{P^{B_0-k}}{(\log N)^{s+1}}\bigg).
\label{eq:m-main}
\end{align}
\end{proposition}

\begin{proof}
For $1\leqslant Q\leqslant P^c$ put
$\mathfrak M(Q)=\{\alpha\in\T:R_P(\alpha)\leqslant Q\}$.
Each point of $\mathfrak M(Q)$ has a representation
\begin{equation}\label{eq:m-coordinates}
\alpha=\frac aq+\frac{t}{P^k}\pmod1,\qquad
(a,q)=1,\qquad q(1+|t|)\leqslant Q.
\end{equation}
The intervals belonging to distinct reduced fractions modulo one are
disjoint, since $2Q^2<P^k$. In particular,
$\operatorname{meas}(\mathfrak M(Q))\ll Q^2P^{-k}$.

\smallskip
\noindent{\it Comparison with ordinary primes.}
Write
\begin{equation*}
U_b(\alpha)=\sum_{p\leqslant P}b p^{b-1}e(\alpha p^k).
\end{equation*}
Choose common exponents $c_0,\delta$ in Proposition \ref{prop:ap}
for the $\gamma_i$, with $\delta<1/4$, and take
\begin{equation*}
 0<c<\min\{1/10,c_0/2,\delta/8\}.
\end{equation*}
For $\alpha\in\mathfrak M$ write $\alpha=a/q+t/P^k$ as in
\eqref{eq:m-coordinates}. For $(\gamma,b)=(\gamma_i,b_i)$,
\begin{equation*}
 \sum_{\substack{p\leqslant P^{1/2}\\p\in\PP_\gamma}}p^{b-\gamma}
 +\sum_{p\leqslant P^{1/2}}p^{b-1}
 \ll P^{(b-\gamma)/2}P^{\gamma/2}+P^{b/2}\ll P^{b/2}.
\end{equation*}
On each remaining dyadic interval $(Y,2Y]$, truncated if necessary,
$q\leqslant P^c\leqslant Y^{c_0}$ and $p\nmid q$. The function
\begin{equation*}
\frac{b x^{b-1}}{\log x}e(t x^k/P^k)
\end{equation*}
has supremum and total variation $\ll Y^{b-1}(1+|t|)$ on this interval.
Applying Proposition \ref{prop:ap} and partial summation in each reduced
residue class, we obtain
\begin{align*}
F_{\gamma,b}(\alpha;P)-U_b(\alpha)
 \ll & \,\, P^{b/2}+q(1+|t|)\sum_Y Y^{b-\delta}\\
 \ll & \,\, P^{b/2}+P^{b-\delta+c}.
\end{align*}
For $\gamma=1$ the two sums coincide. Since both sums are
$O(P^b)$ and $\operatorname{meas}(\mathfrak M)\ll P^{2c-k}$, we obtain
\begin{align*}
 \int_{\mathfrak M}\bigg|\prod_{i=1}^s F_{\gamma_i,b_i}(\alpha;P)
 -\prod_{i=1}^s U_{b_i}(\alpha)\bigg|\dd\alpha
 \ll & \,\, P^{B_0-k-\delta+3c}\\
 \ll & \,\, P^{B_0-k-\delta/2}.
\end{align*}

\smallskip
\noindent{\it Pruning.}
We adapt the calculation in \cite[\S 7]{Guo} to the weights $b p^{b-1}$.
For $P^{3/4}\leqslant Y\leqslant P$, the fraction in
\eqref{eq:m-coordinates} satisfies $q\leqslant 2P^c\leqslant Y$ and
$|q\alpha-a|<2P^cY^{-k}$, on choosing a suitable representative of
$\alpha$. By \cite[Theorem 2]{Kumchev} with parameter $2P^c$,
\begin{align*}
\sum_{Y<p\leqslant2Y}e(\alpha p^k)
 \ll & \,\, P^{c/2}Y^{11/20+\eps}
 +\frac{q^\eps Y(\log P)^{C}}{(q+Y^k|q\alpha-a|)^{1/2}}\\
 \ll & \,\, \frac{q^{-1/2+\eps}Y(\log P)^{C}}
 {(1+(Y/P)^k|t|)^{1/2}},
\end{align*}
where $C$ is an absolute constant. In the last step we used
$q+Y^k|q\alpha-a|\leqslant P^c$ and $P^c\leqslant Y^{9/20-\eps}$.
Put $V=P(1+|t|)^{-1/k}$. A dyadic splitting of $[2,x]$, separating
the terms with $Y\leqslant V$ from those with $Y>V$, gives
\begin{equation*}
\sum_{p\leqslant x}e(\alpha p^k)
\ll P^{3/4}+q^{-1/2+\eps}(\log P)^C\min(x,V)
\qquad(2\leqslant x\leqslant P),
\end{equation*}
since $k/2>1$. By partial summation above $P^{3/4}$ and
$\int_1^P x^{b-2}\min(x,V)\dd x\ll V^b\log P$, we get
\begin{align}
U_b(\alpha) \ll & \,\, P^{3b/4}+q^{-1/2+\eps}(\log P)^{C+1}V^b\notag\\
 \ll & \,\, P^b(\log P)^{C+1}q^{-1/2+\eps}(1+|t|)^{-b/k}.
\label{eq:m-prune}
\end{align}
Indeed, $q^{1/2}(1+|t|)^{b/k}\leqslant P^{c/2}$.

Fix $A>s+1$, and put $Q=(\log P)^H$ with $H$ sufficiently large in
terms of $k$ and $A$. As $B_0/k>8/5$ and $s\geqslant7$, we have
\begin{equation}\label{eq:m-tail}
\sum_{q=1}^{\infty}q^{1-s/2+s\eps}
\int_{q(1+|t|)>Q}(1+|t|)^{-B_0/k}\dd t
\ll Q^{-1/4}
\end{equation}
for sufficiently small $\eps$, on inserting $(q(1+|t|)/Q)^{1/4}$
in the integrand. Hence by \eqref{eq:m-prune},
\begin{equation*}
\int_{\mathfrak M\setminus\mathfrak M(Q)}
\prod_{i=1}^s |U_{b_i}(\alpha)|\dd\alpha
\ll P^{B_0-k}(\log P)^{s(C+1)} Q^{-1/4}
\ll P^{B_0-k}(\log P)^{-A}.
\end{equation*}

\smallskip
\noindent{\it The principal term.}
Put
\begin{equation*}
v_b(t)=P^{-b}\int_2^P\frac{b x^{b-1}}{\log x}e(tx^k/P^k)\dd x.
\end{equation*}
For $\alpha\in\mathfrak M(Q)$ the Siegel--Walfisz theorem
\cite{Davenport} and partial summation give, for every fixed $D>0$,
\begin{equation}\label{eq:m-sw}
U_b(\alpha)=P^b C_k(q,a)v_b(t)+O_D(P^b(\log P)^{-D}).
\end{equation}
In fact, the initial ranges up to $P^{1/2}$ contribute $O(P^{b/2})$.
Above $P^{1/2}$ we apply the theorem to the sum of $\log p$ in each
reduced class with error $O_E(x(\log x)^{-E})$, where $E>D+H+1$.
The total error is $\ll q(1+|t|)P^b(\log P)^{-E}$.

On putting $y=x^k/P^k$ we obtain
\begin{equation}\label{eq:m-v}
v_b(t)=\int_{2^k/N}^1\frac{b y^{b/k-1}}{\log(Ny)}e(ty)\dd y
\ll (1+|t|)^{-b/k}.
\end{equation}
Indeed, for $|t|>1$ the first derivative test above $1/|t|$
and the trivial estimate below it give
\begin{equation*}
 v_b(t)\ll\int_0^{1/|t|}y^{b/k-1}\dd y+
 |t|^{-1}|t|^{1-b/k}\ll |t|^{-b/k}.
\end{equation*}
By \cite[\S 2, (8)]{Guo}, for $(a,q)=1$ we have
$C_k(q,a)\ll q^{-1/2+\eps}$. Hence the singular series converges
absolutely and uniformly in $N$.
Taking $D>A+2H+1$ in \eqref{eq:m-sw} and using \eqref{eq:m-tail}
and \eqref{eq:m-v} to extend the principal term, we deduce that
\begin{align}
&\int_{\mathfrak M}\prod_{i=1}^s F_{\gamma_i,b_i}(\alpha;P)
 e(-N\alpha)\dd\alpha\notag\\
&\qquad=\mathfrak S_{k,s}(N)\mathfrak J(N)
 +O_A(P^{B_0-k}(\log P)^{-A}),\label{eq:m-exact}\\
&\mathfrak J(N)
 =P^{B_0-k}\int_{\R}\prod_{i=1}^s v_{b_i}(t)e(-t)\dd t.
\notag
\end{align}

\smallskip
\noindent{\it The singular integral.}
Let $y_s=1-y_1-\cdots-y_{s-1}$.
By Fourier inversion at $1$ for the convolution of the densities
in \eqref{eq:m-v}, justified by the absolute convergence above,
\begin{equation*}
\mathfrak J(N)
=P^{B_0-k}\int_{\substack{y_i\geqslant2^k/N\\1\leqslant i\leqslant s}}
 \prod_{i=1}^s\frac{b_i y_i^{b_i/k-1}}{\log(N y_i)}\dd y_1\cdots\dd y_{s-1}.
\end{equation*}
The region on which some $y_j<N^{-1/2}$ contributes
$\ll P^{B_0-k}N^{-\min_i b_i/(2k)}$ by Dirichlet's integral.
On the remaining region
\begin{equation*}
\prod_{i=1}^s\frac1{\log(N y_i)}
=\frac1{(\log N)^s}
 +O\bigg(\frac{\sum_{i=1}^s|\log y_i|}{(\log N)^{s+1}}\bigg).
\end{equation*}
Since the product of the powers $y_i^{b_i/k-1}$ remains integrable
on the open simplex after multiplication by $\sum_i|\log y_i|$,
we may extend the main term to this simplex. Dirichlet's integral
then gives
\begin{equation*}
\mathfrak J(N)
=\frac{\prod_{i=1}^s b_i\Gamma(b_i/k)}{\Gamma(B_0/k)}
 \frac{P^{B_0-k}}{(\log N)^s}
 +O\bigg(\frac{P^{B_0-k}}{(\log N)^{s+1}}\bigg).
\end{equation*}
Substitution in \eqref{eq:m-exact} proves \eqref{eq:m-main}.
\end{proof}

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

For \eqref{eq:ordinary-condition} put $h=0$, $n=s$ and $R=0$,
with empty sums over $j>n$. Under either hypothesis we have
\begin{align}
D' = & \,\, \sum_{i\leqslant n}d_i,\qquad
 W=D'+\sum_{i\leqslant n<j}\frac{a_{ij}\Delta_{ij}}{r_j}
 <(1-R)\tau_k,\label{eq:W}\\
D = & \,\, \sum_{i\leqslant s}d_i\leqslant R+W<1,\qquad
 d_1\leqslant D'/n<\tau_k/s .\label{eq:D}
\end{align}
Indeed, multiplying $r_jd_j\leqslant1+\Delta_{ij}$ by
$a_{ij}/r_j$ and summing gives $D-D'\leqslant R+W-D'$ by
\eqref{eq:capacity}. Moreover,
\begin{equation*}
 R\geqslant h/\lfloor(k+2)/2\rfloor\geqslant h/k,\qquad
 sd_1\leqslant sD'/n<s(1-R)\tau_k/n\leqslant\tau_k .
\end{equation*}
In particular $h\leqslant\lfloor k/2\rfloor$ since $R<1$.
We prove that, for some $\delta>0$,
\begin{equation}\label{eq:minor}
 \int_{\mathfrak m}\prod_{i=1}^s|H_i(\alpha)|\dd\alpha
 \ll P^{-k-\delta}.
\end{equation}

\smallskip
\noindent{\it A pointwise estimate.}
Choose $c>0$ as in Proposition \ref{prop:major}. We first show that
$\sup_{\mathfrak m}|H_1|\ll P^{-\delta_0}$ for some $\delta_0>0$.
The estimates used in the proof of \cite[(18)]{Guo} give, for some
$\rho>0$ depending only on $k$,
\begin{equation*}
 Y^{-1}\sum_{p\sim Y}e(\alpha p^k)
 \ll Y^{-\rho+\eps}+Y^\eps R_Y(\alpha)^{-1/2}.
\end{equation*}
For $\alpha\in\mathfrak m$ and $P^{1-c/(2k)}\leqslant Y\leqslant P$,
\begin{equation*}
 R_Y(\alpha)\geqslant(Y/P)^kR_P(\alpha)>P^{c/2}.
\end{equation*}
Summing dyadically and applying Proposition \ref{prop:global}
with \eqref{eq:D}, we obtain, for some $\delta_1>0$,
\begin{equation*}
 \max_{X\leqslant P}|F_{1,1}(\alpha;X)|
 +\max_{X\leqslant P}|F_{\gamma_1,1}(\alpha;X)|
 \ll P^{1-\delta_1}.
\end{equation*}
This suffices for $b_1=1$. For $b_1=\gamma_1$ put
$Y=P^{1-\delta_1/2}$. Partial summation above $Y$ gives
\begin{align*}
 H_1(\alpha)
 \ll & \,\, P^{-\gamma_1}
 (Y^{\gamma_1}+Y^{\gamma_1-1}P^{1-\delta_1})\\
 \ll & \,\, P^{-\gamma_1\delta_1/2}.
\end{align*}

\smallskip
\noindent{\it The measure of a common level set.}
In proving \eqref{eq:minor}, we may suppose that $|H_i|\leqslant1$
after dividing each $H_i$ by a suitable constant. We can discard the part on which any
$|H_i|<P^{-10k}$ at a cost $O(P^{-10k})$. Split the remaining part of
$\mathfrak m$ into sets on which
\begin{equation*}
 \tfrac12 P^{-x_i}<|H_i|\leqslant P^{-x_i}\quad(1\leqslant i\leqslant s),
 \qquad A=x_1+\cdots+x_s\geqslant\delta_0/2 ,
\end{equation*}
using dyadic values of $P^{-x_i}$. Let $\mathcal E$ be one such set.
Put $K=k+1$. Choose $W/(1-R)<\tau'<\tau_k$ and then
$0<\sigma<\sigma_k$ such that
\begin{equation*}
 k\sigma>\tau',\qquad
 \begin{cases}
  2\sigma>\tau', & k=3,\\
  kK\sigma>8\tau', & 4\leqslant k\leqslant10,\\
  k\sigma>2\tau', & k\geqslant11.
 \end{cases}
\end{equation*}
For $k=3$, we have $\tau'/2<\tau_3/2=\sigma_3$.
For $4\leqslant k\leqslant10$, \eqref{eq:dk} gives
$kK\sigma_k-8\tau_k\geqslant5/48$. For $k\geqslant11$ we have
$k\sigma_k=1/(3(k-1))>4/k^2>2\tau_k$.
In this case take $t<t_k$ in Proposition \ref{prop:multi} so close
to $t_k$ that $1+t>k^2\tau'$. These choices are independent of
$\mathcal E$.

We have
\begin{equation}\label{eq:z}
 \operatorname{meas}(\mathcal E)\ll P^{-k+z+\eps},
\end{equation}
where $z$ is the minimum of $k$ and the applicable upper bounds below.
For $1\leqslant i\leqslant n$ they are
\begin{align}
 z \leqslant & \,\, 2kx_i+kd_i,\label{eq:zc}\\
 z \leqslant & \,\, \max\{Kx_i+2d_i,\ 2Bx_i+Bd_i-1-t\}
 &&(2x_i+d_i\leqslant\tau'),\label{eq:zm}\\
 z \leqslant & \,\, Kx_i &&(4x_i+d_i\leqslant\sigma),\label{eq:ze}\\
 z \leqslant & \,\, 2kx_i &&(2x_i+d_i\leqslant\sigma),\label{eq:zs}
\end{align}
where the second term in the maximum is omitted for $k\leqslant10$.
For $i\leqslant n<j$, Proposition \ref{prop:mix} gives the additional
bounds
\begin{equation}\label{eq:zx}
 z\leqslant (k+1-r_j)(2x_i+d_i)+2r_jx_j+\Delta_{ij}.
\end{equation}

To verify \eqref{eq:zc}, use \eqref{eq:dw} with
$\sum_{p\in T_i}|w_i(p)|^2\ll P^{-\gamma_i}$. For the next three
bounds split the range $p\leqslant P$ into dyadic intervals
$(M,2M]$, where $M=P^{1-v}$. Each part of $H_i$ has the form
$P^{-b_iv}T(\alpha)$ with the coefficients of Section \ref{sec:kernel}.
For each $\alpha\in\mathcal E$ some such interval satisfies
\begin{equation*}
 |T(\alpha)|\gg P^{-x_i+b_i v}/\log P .
\end{equation*}
Since $T\ll1$ and $x_i\leqslant1/4$, we have
$b_iv\leqslant x_i+O(\log\log P/\log P)$, whence $M\gg P^{1/2}$.
We may therefore apply Proposition \ref{prop:levels} with
\begin{equation*}
 a=\frac{x_i-b_iv}{1-v}+O\bigg(\frac{\log\log P}{\log P}\bigg),
 \qquad \xi=\tfrac12\min\{\tau_k-\tau',\sigma_k-\sigma\}.
\end{equation*}
Choosing the error in $a$ positive and sufficiently large ensures
$|T(\alpha)|>M^{-a}$ and $0\leqslant a\leqslant x_i+o(1)$.
To pass from $M$ to $P$, note that $d_i\leqslant D'<\tau_k\leqslant1/K$
for $i\leqslant n$, whence $Kb_i\geqslant k$. For the first term
of \eqref{eq:medium} we have
\begin{align*}
 kv+(1-v)(4a+2d_i)
 \leqslant & \,\, kv+(1-v)(Ka+2d_i)\\
 = & \,\, Kx_i+2d_i-(Kb_i+2d_i-k)v+o(1)\\
 \leqslant & \,\, Kx_i+2d_i+o(1).
\end{align*}
For $k\geqslant11$ the second term gives
\begin{align*}
 kv+(1-v)(2Ba+Bd_i-1-t)
 = & \,\, 2Bx_i+Bd_i-1-t\\
 & \,\,\quad -(2Bb_i+Bd_i-k-1-t)v+o(1)\\
 \leqslant & \,\, 2Bx_i+Bd_i-1-t+o(1),
\end{align*}
since $2Bb_i\geqslant2k^2$. Applying the first calculation with
$(K,0)$ and $(2k,0)$ in place of $(K,2d_i)$ gives \eqref{eq:ze}
and \eqref{eq:zs}, respectively. Summing over the $O(\log P)$
intervals and adjusting $\eps$ gives the stated bounds.

\smallskip
\noindent{\it Comparison of the exponents.}
By \eqref{eq:z},
\begin{equation*}
 \int_{\mathcal E}\prod_{i=1}^s|H_i(\alpha)|\dd\alpha
 \ll P^{-k+z-A+\eps}.
\end{equation*}
It suffices to bound $A-z$ below by a fixed positive constant.
For $z\leqslant\delta_0/4$ we have $A-z\geqslant\delta_0/4$.
Suppose henceforth that $z>\delta_0/4$.
For each $i\leqslant n$, either $2x_i+d_i>\tau'$ or
\eqref{eq:zm} holds. Since $K\geqslant4$, in both cases
\begin{equation}\label{eq:minimum}
 x_i+d_i/2\geqslant
 \min\bigg\{\frac zK,\frac{\tau'}2,\frac{z+1+t}{2B}\bigg\},
\end{equation}
where the last entry is used only for $k\geqslant11$.

\smallskip
\noindent{\it The minimum is $z/K$.} If $2x_i+d_i\geqslant\tau'$
for some $i\leqslant n$, then by summing \eqref{eq:minimum} over
the remaining $n-1\geqslant K$ positions we get
\begin{equation*}
 A-z\geqslant(n-1-K)z/K+(\tau'-D')/2
 \geqslant(\tau'-D')/2>0.
\end{equation*}
We may thus assume $2x_i+d_i<\tau'$ for all $i\leqslant n$.

For $z\leqslant K\sigma/4$, either \eqref{eq:ze} applies or
$4x_i+d_i\geqslant\sigma$. In both cases
$Kx_i\geqslant z(1-d_i/\sigma)$. Hence
\begin{equation*}
 K(A-z)\geqslant z(n-K-D'/\sigma)
 \geqslant \frac{\delta_0}4(1-R)(k-\tau'/\sigma)>0,
\end{equation*}
since $n-K=k-h\geqslant k(1-R)$ and $D'<(1-R)\tau'$.

Suppose that $z>K\sigma/4$. For $4\leqslant k\leqslant10$,
summing \eqref{eq:zm} gives
\begin{equation*}
 K(A-z)\geqslant(n-K)z-2D'
 >(1-R)(kK\sigma/4-2\tau')>0 .
\end{equation*}
For $k\geqslant11$, summing \eqref{eq:minimum} gives
\begin{equation*}
 A-z\geqslant(n-K)z/K-D'/2
 >(1-R)(k\sigma/4-\tau'/2)>0 .
\end{equation*}
For $k=3$ we have $z>\sigma$. If $h=1$, then $R=1/2$ and
\eqref{eq:zm} gives
\begin{equation*}
 4(A-z)\geqslant 2z-2D'>2\sigma-\tau'>0.
\end{equation*}
Let $h=0$. If \eqref{eq:zs} applies at all seven indices, then
$A-z\geqslant z/6>\sigma/6$. Otherwise $4x_i\geqslant2\sigma-2d_i$
for some $i$. Applying \eqref{eq:zm} at the other six indices yields
\begin{equation*}
 4(A-z)\geqslant2z+2\sigma-2D'>2(2\sigma-\tau')>0.
\end{equation*}

\smallskip
\noindent{\it The remaining cases.}
Suppose that $z/K$ exceeds the minimum in \eqref{eq:minimum}.
Put
\begin{equation*}
 e_i=x_i+d_i/2-z/(2k)\quad(i\leqslant n),\qquad
 v=\frac{\max(0,k\tau'-z)}{2(k+1)} .
\end{equation*}
By \eqref{eq:zc}, $e_i\geqslant0$. If $z<k\tau'$, then
\begin{align*}
 \frac{\tau'}2-\frac z{2k}
 = \frac{k\tau'-z}{2k}\geqslant v,\qquad
 \frac{z+1+t}{2B}-\frac z{2k}
 =  \frac{1+t-kz}{2k(k+1)}>v\qquad(k\geqslant11),
\end{align*}
since $1+t>k^2\tau'$ in the second case. Thus $e_i\geqslant v$
for all $i\leqslant n$.
Substituting $x_i+d_i/2=z/(2k)+e_i$ into \eqref{eq:zx} gives
\begin{equation*}
 x_j\geqslant\bigg(1-\frac1{r_j}\bigg)\frac z{2k}
       -\frac{k+1-r_j}{r_j}e_i-\frac{\Delta_{ij}}{2r_j}.
\end{equation*}
Multiply by $a_{ij}$ and sum first over $i$ and then over $j$.
By \eqref{eq:capacity}, the coefficients of the $e_i$ below are
nonnegative and their sum is
$n-\sum_{j>n}(k+1-r_j)/r_j=s-(k+1)R$. Hence by \eqref{eq:W},
\begin{align*}
 A-z \geqslant & \,\, (1-R)\frac z{2k}-\frac W2
 +\sum_{i=1}^n\bigg(1-\sum_{j=n+1}^s
                   \frac{k+1-r_j}{r_j}a_{ij}\bigg)e_i\\
  \geqslant & \,\, (1-R)\frac z{2k}-\frac W2+\{s-(k+1)R\}v
  \geqslant  \frac{(1-R)\tau'-W}{2}>0 .
\end{align*}
In the last step we used $s-(k+1)R\geqslant(k+1)(1-R)/k$ and
\begin{equation*}
 \frac z{2k}+\frac{k+1}{k}v
 =\frac{\max(z,k\tau')}{2k}\geqslant\frac{\tau'}2 .
\end{equation*}
For the fixed types $\gamma_1,\ldots,\gamma_s$ we thus have
$A-z\geqslant2\delta$ for some $0<\delta<1$ independent of $\mathcal E$. Taking $\eps<\delta/2$ and summing over the level
sets, we obtain
\begin{equation*}
 \int_{\mathfrak m}\prod_{i=1}^s|H_i(\alpha)|\dd\alpha
 \ll P^{-10k}+(\log P)^sP^{-k-2\delta+\eps}
 \ll P^{-k-\delta},
\end{equation*}
as required in \eqref{eq:minor}.

\smallskip
\noindent{\it Completion of the proof.}
By orthogonality, Proposition \ref{prop:major} and \eqref{eq:minor}
give \eqref{eq:main} with repetitions allowed. If $p_i=p_j$, bound
the weights by $O(P^{B_0-s+D})$ and enlarge the remaining sums to
sums over positive integers. With $f(\alpha)=\sum_{x\leqslant P}
e(\alpha x^k)$, the contribution for these two positions is
\begin{align*}
  \ll  P^{B_0-s+D}\int_\T |f(2\alpha)f(\alpha)^{2k-1}|\dd\alpha
  \ll  P^{B_0-s+D}\int_\T |f(\alpha)|^{2k}\dd\alpha
 \ll P^{B_0-k-1+D+\eps},
\end{align*}
by H\"older's inequality, periodicity and \eqref{eq:dw}.
Since $D<1$ by \eqref{eq:D}, the sum over $i<j$ is absorbed
in the error term of \eqref{eq:main}. This proves Theorem \ref{thm:main}.

If we retain the singular integral in \eqref{eq:m-exact}, the same
argument gives the main term $\mathfrak S_{k,s}(N)\mathfrak J(N)$
with error $O_A(P^{B_0-k}/(\log P)^A)$ for every fixed $A>0$.

\section*{Declaration}
OpenAI Codex (GPT-6.2) assisted with this research and the preparation of this paper.

\end{document}